\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\definecolor{phI}{RGB}{231,240,251}
\definecolor{phII}{RGB}{248,176,92}
\definecolor{phIII}{RGB}{202,233,223}
\definecolor{inkblue}{RGB}{27,67,131}
\definecolor{inkgreen}{RGB}{0,96,77}
\definecolor{inkred}{RGB}{157,57,16}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\hypersetup{
  pdftitle={Sharp Liquidity Commitments in Rogers-Veraart Networks: Exact Constants on the Full Recovery Square [0,1] x [0,1]},
  pdfauthor={James Kurz}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\numberwithin{figure}{section}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=3pt}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\cnet}{c_{\mathrm{net}}}
\newcommand{\csol}{c_{\mathrm{sol}}}
\newcommand{\pb}{\bar p}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\lean}[1]{\path{#1}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\title[Sharp liquidity commitments on the full recovery square]{Sharp Liquidity Commitments in Rogers--Veraart Networks:\\ Exact Constants on the Full Recovery Square $[0,1]^2$}
\author{James Kurz}
\email{james.kurz@gmail.com}
\date{December 2026}
\thanks{ORCID: \href{https://orcid.org/0009-0005-1784-7675}{0009-0005-1784-7675}. JEL Classification: G01, G21, G28, C61. Companion Lean~4 formalization, verification scripts, and source archive: \href{https://doi.org/10.5281/zenodo.25570879}{doi:10.5281/zenodo.25570879}.}

\begin{document}

\begin{abstract}
For every number of banks $n\ge2$ and every pair of recovery rates $(a,b)\in[0,1]^2$, we determine the sharp liquidity commitment that rules out self-fulfilling default in a solvent Rogers--Veraart network. The commitment is measured against the debt that banks cannot cover from outside assets alone. Two banks suffice to attain or approach the worst case at every point of the square. This extends the one-half bound of Jackson and Pernoud (2024) at zero recovery. The extremal pair changes from a balanced pair to one with a finite outside position and then to a limit in which one bank's outside position grows without bound.

For $0\le a\le b<1$, one random rescue order also controls each bank's expected injection. After removing surplus claims, it satisfies $\E_T[s_i^*]\le c^*(a,b)r_i$, where $r_i$ is the bank's remaining claim and $c^*$ is the sharp systemwide constant. The proof traces missing payments backward and counts repeated visits using one clock per bank. For balanced networks we also give a deterministic two-order guarantee and quantify the improvement from bilateral netting.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{How much cash guarantees full payment?}
For solvent networks with any fixed number $n\ge2$ of banks, the worst-case cost is a sharp fraction $c^*(a,b)$ of the total shortfall. We determine that fraction on the entire recovery square $[0,1]^2$. Two banks already give the worst case. The formula extends the one-half guarantee of Jackson and Pernoud \cite{JP} at $(0,0)$ to separate recovery rates, with an expected liquidity bound for each bank when $a\le b<1$.

A bank is solvent here if it can pay in full when its debtors pay in full. A freeze can still sustain itself if each bank waits for the others to pay. Under the clearing rule of Rogers and Veraart \cite{RV}, a defaulting bank pays out a fraction $a$ of its outside assets, including any injected cash, and a fraction $b$ of its interbank receipts. We measure the upfront cash needed to make full payment the only clearing outcome. Once everyone pays, each bank can return its injection.

Write $L_{ij}$ for debt from $i$ to $j$, $d_i$ for debt to outside creditors and $e_i$ for outside assets. All are nonnegative. Set
\[
 \pb_i=d_i+\sum_j L_{ij},\qquad r_i=(\pb_i-e_i)_+,\qquad S=\sum_i r_i .
\]
The shortfall $r_i$ is the part of bank $i$'s debt that must be covered by receipts. Let $B$ be the infimum of total injections that secure full payment. For $b<1$ we can compute a clearing injection $s^*$ for each rescue order by solving a triangular system after reducing claims to $r_i$ (Lemma~\ref{lem:reduce}). The reduction preserves $S$, and the injection also clears the original network.

\subsection{The sharp fraction}
For $b<1$ put $q=b(b-a)$, $\lambda=bq$ and $\nu=1-b-q$. Define
\begin{equation}\label{eq:cstar}
  c^*(a,b)=
  \begin{cases}
   \dfrac{1-b^2}{2(1-q)} & \lambda\le\nu \quad\text{(Phase I)},\\[5mm]
   \dfrac{(1-b)^2(1+b)}{(\sqrt\lambda+\sqrt\nu)^2}
       & \nu<\lambda,\ \lambda(1-a)^2<\nu(1-ab)^2 \quad\text{(Phase II)},\\[5mm]
   \dfrac{(1-a)(1-ab)}{2-a-ab} & \text{otherwise (Phase III)}.
  \end{cases}
\end{equation}
On the upper edge put $c^*(a,1)=(1-a)/2$.

\begin{theorem}[Solvent networks of every size]\label{thm:open}
Fix $n\ge2$ and $(a,b)\in[0,1]^2$. Suppose $L_{ii}=0$, $\pb_i\le e_i+\sum_j L_{ji}$ for every bank and $S>0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The supremum of $B/S$ over these $n$-bank networks equals $c^*(a,b)$. In particular the supremum $\csol(a,b)$ over all sizes has this same value.
\item For $b<1$ the balanced constant $c(a,b)$ in \eqref{eq:const} remains sharp precisely when $a=0$ or $b(1+b)(b-a)\le1-b$.
\item For $0\le a\le b<1$, the order drawn by the clocks of Theorem~\ref{thm:clock} gives, simultaneously for every bank,
\begin{equation}\label{eq:perbank}
   \E_T[s_i^*]\le c^*(a,b)\,r_i .
\end{equation}
\end{enumerate}
\end{theorem}

Every draw clears the network. The bound in \eqref{eq:perbank} averages over orders. Summing the bounds shows that some order costs at most $c^*S$. For $a>b$ a different construction compares an order with its reverse. On the edge $b=1$ the infimum need not be attained.

Figure~\ref{fig:phase} shows how the worst pair changes. In Phase I equal reciprocal debts suffice. In Phase II the worst pair has outside assets at one bank and the maximizing claim ratio is strictly between zero and one. In Phase III that ratio tends to zero. When $a=0$ all three formulas give the same value wherever applicable. At $(a,b)=(0.4,0.9)$ the sharp fraction rises from $17.3\%$ under balance to $31.0\%$ with outside positions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,>=Stealth]
\def\lowerphase{
    (0,0.543689) (0.025,0.550824) (0.05,0.558123) (0.075,0.56559) (0.1,0.57323) 
    (0.125,0.581047) (0.15,0.589045) (0.175,0.59723) (0.2,0.605605) (0.225,0.614176) 
    (0.25,0.622947) (0.275,0.631923) (0.3,0.641109) (0.325,0.65051) (0.35,0.660129) 
    (0.375,0.669973) (0.4,0.680046) (0.425,0.690352) (0.45,0.700895) (0.475,0.711681) 
    (0.5,0.722714) (0.525,0.733998) (0.55,0.745536) (0.575,0.757334) (0.6,0.769394) 
    (0.625,0.78172) (0.65,0.794315) (0.675,0.807182) (0.7,0.820325) (0.725,0.833744) 
    (0.75,0.847443) (0.775,0.861423) (0.8,0.875686) (0.825,0.890232) (0.85,0.905062) 
    (0.875,0.920177) (0.9,0.935576) (0.925,0.951259) (0.95,0.967225) (0.975,0.983473) 
    (1,1)}
\def\upperphase{
    (0,0.543689) (0.025,0.552049) (0.05,0.560553) (0.075,0.569204) (0.1,0.578003) 
    (0.125,0.586951) (0.15,0.59605) (0.175,0.605301) (0.2,0.614704) (0.225,0.624263) 
    (0.25,0.633977) (0.275,0.643847) (0.3,0.653875) (0.325,0.664061) (0.35,0.674406) 
    (0.375,0.684912) (0.4,0.695578) (0.425,0.706405) (0.45,0.717393) (0.475,0.728544) 
    (0.5,0.739858) (0.525,0.751334) (0.55,0.762972) (0.575,0.774774) (0.6,0.786739) 
    (0.625,0.798866) (0.65,0.811156) (0.675,0.823609) (0.7,0.836223) (0.725,0.848999) 
    (0.75,0.861936) (0.775,0.875034) (0.8,0.888291) (0.825,0.901708) (0.85,0.915282) 
    (0.875,0.929015) (0.9,0.942903) (0.925,0.956947) (0.95,0.971145) (0.975,0.985497) 
    (1,1)}
\def\clipline{
    (0,0.618034) (0.025,0.625) (0.05,0.632079) (0.075,0.639274) (0.1,0.646586) 
    (0.125,0.654016) (0.15,0.661566) (0.175,0.669238) (0.2,0.677033) (0.225,0.684953) 
    (0.25,0.693) (0.275,0.701176) (0.3,0.709481) (0.325,0.717918) (0.35,0.726487) 
    (0.375,0.735191) (0.4,0.744031) (0.425,0.753008) (0.45,0.762123) (0.475,0.771379) 
    (0.5,0.780776) (0.525,0.790316) (0.55,0.8) (0.575,0.809829) (0.6,0.819804) 
    (0.625,0.829926) (0.65,0.840197) (0.675,0.850617) (0.7,0.861187) (0.725,0.871909) 
    (0.75,0.882782) (0.775,0.893808) (0.8,0.904988) (0.825,0.916321) (0.85,0.927809) 
    (0.875,0.939451) (0.9,0.951249) (0.925,0.963203) (0.95,0.975312) (0.975,0.987578) 
    (1,1)}
\begin{scope}[x=5.55cm,y=5.55cm]
  \fill[phIII] (0,0) rectangle (1,1);
  \fill[phII] (0,0) -- plot coordinates {\upperphase} -- (1,0) -- cycle;
  \fill[phI] (0,0) -- plot coordinates {\lowerphase} -- (1,0) -- cycle;
  \draw[inkred,thin] plot coordinates {\lowerphase};
  \draw[inkred,thin] plot coordinates {\upperphase};
  \draw[inkgreen,dashed] plot coordinates {\clipline};
  \draw (0,0) rectangle (1,1);
  \foreach \v in {0,0.5,1}{
    \draw (\v,0)--++(0,-.015) node[below] {$\v$};
    \draw (0,\v)--++(-.015,0) node[left] {$\v$};}
  \node at (.5,-.145) {Outside recovery $a$};
  \node[rotate=90] at (-.165,.5) {Interbank recovery $b$};
  \node[align=center,inkblue] at (.45,.29) {\textbf{I}\\Balanced pair};
  \node[align=center,inkgreen] at (.23,.88) {\textbf{III}\\One-sided limit};
  \draw[inkred,thin,<-] (.52,.741)--(.66,.56) node[below,align=center] {\textbf{II}\\Interior optimum};
  \node[above,font=\small] at (.5,1.02) {(a) Extremal networks};
\end{scope}
\begin{scope}[xshift=7.65cm,x=5.55cm,y=11.1cm]
  \foreach \v in {0.1,0.2,0.3,0.4,0.5}{\draw[gray!30,thin] (0,\v)--(1,\v);}
  \draw[gray!50] (1,0)--(1,.5);
  \draw (0,.5)--(0,0)--(1,0);
  \foreach \v in {0,0.5,1}{\draw (\v,0)--++(0,-.0075) node[below] {$\v$};}
  \foreach \v in {0,0.1,0.2,0.3,0.4,0.5}{\draw (0,\v)--++(-.015,0) node[left] {$\v$};}
  \node at (.5,-.0725) {Interbank recovery $b$};
  \node[rotate=90] at (-.165,.25) {Sharp fraction $c^*(a,b)$};
  \draw[inkblue,thick] plot coordinates {
    (0,0.5) (0.02,0.498007) (0.04,0.496025) (0.06,0.49405) (0.08,0.492076) 
    (0.1,0.490099) (0.12,0.488114) (0.14,0.486117) (0.16,0.484102) (0.18,0.482065) 
    (0.2,0.48) (0.22,0.477903) (0.24,0.475767) (0.26,0.473588) (0.28,0.471358) 
    (0.3,0.469072) (0.32,0.466722) (0.34,0.464301) (0.36,0.4618) (0.38,0.45921) 
    (0.4,0.456522) (0.42,0.453724) (0.44,0.450805) (0.46,0.447751) (0.48,0.444547) 
    (0.5,0.441176) (0.52,0.43762) (0.54,0.433856) (0.56,0.42986) (0.58,0.425603) 
    (0.6,0.421053) (0.605605,0.41972) (0.614704,0.41838) (0.62,0.418138) (0.64,0.417225) 
    (0.66,0.416307) (0.68,0.415385) (0.7,0.414458) (0.72,0.413527) (0.74,0.412591) 
    (0.76,0.41165) (0.78,0.410706) (0.8,0.409756) (0.82,0.408802) (0.84,0.407843) 
    (0.86,0.40688) (0.88,0.405911) (0.9,0.404938) (0.92,0.40396) (0.94,0.402978) 
    (0.96,0.40199) (0.98,0.400998) (1,0.4)};
  \node[right,inkblue] at (1,0.4) {$a=0.2$};
  \draw[inkgreen,thick] plot coordinates {
    (0,0.5) (0.02,0.495048) (0.04,0.490181) (0.06,0.485386) (0.08,0.48065) 
    (0.1,0.475962) (0.12,0.471308) (0.14,0.466679) (0.16,0.462064) (0.18,0.457451) 
    (0.2,0.45283) (0.22,0.448191) (0.24,0.443524) (0.26,0.438818) (0.28,0.434062) 
    (0.3,0.429245) (0.32,0.424357) (0.34,0.419385) (0.36,0.414318) (0.38,0.409143) 
    (0.4,0.403846) (0.42,0.398413) (0.44,0.392829) (0.46,0.387078) (0.48,0.381141) 
    (0.5,0.375) (0.52,0.368634) (0.54,0.36202) (0.56,0.355132) (0.58,0.347945) 
    (0.6,0.340426) (0.62,0.332541) (0.64,0.324253) (0.66,0.315519) (0.68,0.30629) 
    (0.7,0.296512) (0.72,0.286122) (0.722714,0.284661) (0.739858,0.278775) (0.74,0.278761) 
    (0.76,0.276786) (0.78,0.274775) (0.8,0.272727) (0.82,0.270642) (0.84,0.268519) 
    (0.86,0.266355) (0.88,0.264151) (0.9,0.261905) (0.92,0.259615) (0.94,0.257282) 
    (0.96,0.254902) (0.98,0.252475) (1,0.25)};
  \node[right,inkgreen] at (1,0.25) {$a=0.5$};
  \draw[inkred,thick] plot coordinates {
    (0,0.5) (0.02,0.492123) (0.04,0.484472) (0.06,0.47702) (0.08,0.469743) 
    (0.1,0.462617) (0.12,0.455621) (0.14,0.448737) (0.16,0.441945) (0.18,0.435228) 
    (0.2,0.428571) (0.22,0.421958) (0.24,0.415374) (0.26,0.408804) (0.28,0.402235) 
    (0.3,0.395652) (0.32,0.389043) (0.34,0.382394) (0.36,0.375691) (0.38,0.36892) 
    (0.4,0.362069) (0.42,0.355122) (0.44,0.348066) (0.46,0.340886) (0.48,0.333564) 
    (0.5,0.326087) (0.52,0.318436) (0.54,0.310593) (0.56,0.302539) (0.58,0.294253) 
    (0.6,0.285714) (0.62,0.276898) (0.64,0.267779) (0.66,0.25833) (0.68,0.248521) 
    (0.7,0.238318) (0.72,0.227685) (0.74,0.216584) (0.76,0.204969) (0.78,0.192792) 
    (0.8,0.18) (0.82,0.166531) (0.84,0.152318) (0.86,0.137284) (0.875686,0.124863) 
    (0.88,0.121717) (0.888291,0.118262) (0.9,0.116667) (0.92,0.113793) (0.94,0.110714) 
    (0.96,0.107407) (0.98,0.103846) (1,0.1)};
  \node[right,inkred] at (1,0.09999999999999998) {$a=0.8$};
  \draw[black,densely dashed,thick] plot coordinates {
    (0,0.5) (0.02,0.490192) (0.04,0.48074) (0.06,0.471602) (0.08,0.462742) 
    (0.1,0.454128) (0.12,0.445731) (0.14,0.437522) (0.16,0.429478) (0.18,0.421575) 
    (0.2,0.413793) (0.22,0.406111) (0.24,0.398512) (0.26,0.390976) (0.28,0.383489) 
    (0.3,0.376033) (0.32,0.368594) (0.34,0.361156) (0.36,0.353706) (0.38,0.346229) 
    (0.4,0.33871) (0.42,0.331135) (0.44,0.323492) (0.46,0.315764) (0.48,0.307939) 
    (0.5,0.3) (0.52,0.291933) (0.54,0.283723) (0.56,0.275353) (0.58,0.266806) 
    (0.6,0.258065) (0.62,0.24911) (0.64,0.239922) (0.66,0.23048) (0.68,0.220762) 
    (0.7,0.210744) (0.72,0.200399) (0.74,0.189701) (0.76,0.17862) (0.78,0.167122) 
    (0.8,0.155172) (0.82,0.142733) (0.84,0.12976) (0.86,0.116208) (0.88,0.102026) 
    (0.9,0.087156) (0.92,0.071535) (0.94,0.055093) (0.96,0.03775) (0.98,0.019419) 
    (1,0)};
  \node[right,black] at (1,0) {$a=1$};
  \node[above,font=\small] at (.5,.51) {(b) Fixed outside recovery};
\end{scope}
\end{tikzpicture}
\caption{The exact classification for every $n\ge2$. The narrow band between the solid curves gives the radical in \eqref{eq:cstar}. Above the dashed curve $q=1-b$ the clock rate uses $1-b$ in place of $q$. Panel (b) plots the sharp fraction including its value at $b=1$.}\label{fig:phase}
\end{figure}

\subsection{Balanced networks and bilateral netting}
In a balanced network with no outside positions, each bank owes as much as it is owed. Here $S$ equals the total debt $W$. Write $c(a,b)$ for the supremum of $B(L)/W$ in this class. Fix an order $\pi$ and test each bank for solvency assuming earlier banks pay in full and later banks follow the default rule. For $b<1$ these tests give a linear program in the injections. Write $B_\pi$ for its value and $\pi^{\rev}$ for the reverse order.

\begin{theorem}\label{thm:main}
Let $0\le a,b\le1$. Let $L\in\R_{\ge0}^{n\times n}$ satisfy $L\ne0$, $L_{ii}=0$ for all $i$, and $\sum_jL_{ij}=\sum_jL_{ji}$ for all $i$, and let $W=\sum_{i,j}L_{ij}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b<1$, then every order $\pi$ satisfies
\begin{equation}\label{eq:main}
  B_\pi+B_{\pi^{\rev}}\ \le\ W\,\frac{1-b^2}{1-b^2+ab}.
\end{equation}
Moreover $B(L)=\min_\pi B_\pi$. The minimum is attained by an explicit injection that solves a triangular linear system.
\item Two banks that owe each other one unit attain the worst-case ratio
\begin{equation}\label{eq:const}
  c(a,b)=
  \begin{cases}
    \dfrac{1-b^2}{2(1-b^2+ab)} & \text{if } b<1,\\[2mm]
    0 & \text{if } b=1,\ a>0,\\[1mm]
    \tfrac12 & \text{if } b=1,\ a=0.
  \end{cases}
\end{equation}
\end{enumerate}
\end{theorem}

For $b<1$ the constant can be written as
\[
  c(a,b)=\frac12\Bigl(1+\frac{ab}{1-b^2}\Bigr)^{-1}.
\]
It is $\tfrac12$ on both axes $a=0$ and $b=0$. Raising one recovery rate while the other stays at zero therefore does not lower the worst case. When the two recovery rates coincide ($a=b<1$), the formula simplifies to $c(b,b)=(1-b^2)/2$. For example, $40\%$ recovery lowers the worst-case commitment only from $50\%$ to $42\%$ of total debt. In the extremal networks, injected cash reduces the amount needed only if some of it survives the default of the bank that receives it ($a>0$), is passed on by the banks it pays ($b>0$), and so returns. Table~\ref{tab:c} gives some values.

\begin{table}[ht]
\caption{The sharp constant $c(a,b)$ for $b<1$, to three decimals.}\label{tab:c}
\centering
\begin{tabular}{@{}cccccc@{}}
\toprule
$a\,\backslash\,b$ & 0 & 0.25 & 0.5 & 0.75 & 0.9 \\
\midrule
0 & 0.500 & 0.500 & 0.500 & 0.500 & 0.500 \\
0.25 & 0.500 & 0.469 & 0.429 & 0.350 & 0.229 \\
0.5 & 0.500 & 0.441 & 0.375 & 0.269 & 0.148 \\
0.75 & 0.500 & 0.417 & 0.333 & 0.219 & 0.110 \\
1 & 0.500 & 0.395 & 0.300 & 0.184 & 0.087 \\
\bottomrule
\end{tabular}
\end{table}

Bilateral netting cancels the smaller of two opposing debts against the larger. It removes the extremal pair in Theorem~\ref{thm:main} altogether. What is the worst network left after this operation? Let $\cnet(a,b)$ denote the supremum of $B(L)/W$ over balanced networks with $W>0$ and $L_{ij}L_{ji}=0$ for every $i,j$. The simplest example is a directed triangle. A second candidate comes from large networks in which a short walk sees nearly independent ranks. For $b<1$ put
\begin{gather}
  D(a,b)=(1-b)\int_0^1\!\int_0^{J_b(x)}e^{-av}\dd v\dd x,
  \qquad J_b(x)=\int_0^x\frac{\dd u}{1-b+bu},\label{eq:D}\\
  \Delta(a,b)=
  \begin{cases}
   \dfrac{(1-b)^2(a+b)}6 & \text{if } a\le b,\\[3mm]
   \dfrac{(1-b)\,a\,[1-b-b(a-b)]}{8\,(1+b(a-b))}&\text{if } a>b,
  \end{cases}\label{eq:Delta}\\
  V(t)=\frac{t^2}{(1-t)^3}+\frac58\Bigl(\frac1{(1-t)^3}-1\Bigr)-\frac14\Bigl(\frac1{(1-t)^2}-1\Bigr).\label{eq:V}
\end{gather}

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:net}
Let $0\le a,b\le1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b<1$, then
\begin{equation}\label{eq:netbounds}
  \max\Bigl\{D(a,b),\ \frac{1-b^3}{3(1-b^3+ab^2)}\Bigr\}\ \le\ \cnet(a,b)\ \le\ c(a,b)-\Delta(a,b),
\end{equation}
and $\Delta(a,b)>0$ unless $a=b=0$.
\item If $t=\max(a,b)<1$ and $V(t)\le\frac18$, then $\cnet(a,b)=D(a,b)$. This covers all $a,b\le0.07$. In particular $\cnet(0,0)=\frac12$.
\item $\cnet(a,1)=0$ for $a>0$, and $\cnet(0,1)=\frac13$.
\end{enumerate}
\end{theorem}

Netting thus lowers the worst case everywhere except where recovery is zero, or where the constant is already zero. At zero recovery, dense netted networks bring the ratio back to $\tfrac12$ in the limit. For larger recovery rates with $b<1$, the exact netted constant remains open.

\subsection{Method}
The main step is a probabilistic reading of the dual linear program. Let $X_0,X_1,\dots$ be the stationary Markov chain that moves from a debtor to one of its creditors with probability proportional to the debt. We show that $B_\pi/W$ equals $1-b$ times the expected discounted score of the times at which this walk reaches a new weak minimum in the order $\pi$. Reversing $\pi$ turns minima into maxima \emph{of the same walk}. The inequality \eqref{eq:main} then compares two record processes on one path. If $a\le b$, the comparison holds path by path. If $a>b>0$, it fails for some paths and holds only in stationary expectation (Example~\ref{ex:path}).

With outside creditors the walk can leave the network, and the vector of debts is no longer stationary but \emph{excessive}: one step of the walk does not increase it. This is enough for both cases of the comparison. The masses of the walks that survive $n$ steps form a nonincreasing convex sequence, and for $a\le b$ the bound becomes a telescoping sum. To obtain \eqref{eq:perbank}, we trace the payments that reach a given bank backward to their sources. A return to the bank lets us restart the estimate even though repeated visits use the same clocks. The first step then reduces to a comparison with a two-bank network.

\subsection{Related work}\label{sec:prior}
Table~\ref{tab:prior} places the results. Eisenberg and Noe \cite{EN} introduced clearing vectors without default costs. Rogers and Veraart \cite{RV} added the recovery rates used here, studied the greatest and least clearing vectors, and asked when solvent banks have an incentive to rescue failing ones.

\begin{table}[ht]
\caption{Prior work and the present contribution.}\label{tab:prior}
\centering\small
\begin{tabularx}{\textwidth}{@{}L{3.35cm}L{3.75cm}Y@{}}
\toprule
Reference & Setting & Contribution and relation to this paper\\
\midrule
Eisenberg and Noe (2001) \cite{EN} & Clearing without default costs & Existence of clearing vectors, conditions for uniqueness, and computation.\\
\addlinespace
Rogers and Veraart (2013) \cite{RV} & Default costs $(\alpha,\beta)$ & Greatest and least clearing vectors, and rescue consortia. We use this clearing rule with $(a,b)=(\alpha,\beta)$.\\
\addlinespace
Egressy and Wattenhofer (2021) \cite{EW} & Central bank bailouts with given resources and objectives & NP-hardness of optimal bailouts under various objectives, and strategic exploitation of bailouts by banks.\\
\addlinespace
Jackson and Pernoud (2024) \cite{JP} & Credit freezes, dependency cycles and equilibrium multiplicity & Hardness of optimal bailouts, and a bailout policy that costs at most half of total debt. This is the baseline $c(0,0)\le\frac12$ in the zero-recovery regime $\alpha=\beta=0$.\\
\addlinespace
This paper & Solvent networks at all recovery rates & The exact fraction $c^*$ for every size and a per-bank guarantee for $a\le b<1$. For balanced networks we obtain the reverse-pair inequality and sharper bounds after netting.\\
\bottomrule
\end{tabularx}
\end{table}

The closest result is that of Jackson and Pernoud \cite{JP}. They study how dependency cycles create multiple equilibria and credit freezes, and they show that solvency can be secured at a cost of at most half of the outstanding debt. In our setting their bound is the case $a=b=0$ of Theorem~\ref{thm:main}, and the value $\tfrac12$ there should be credited to them. Remark~\ref{rem:zero} shows why this case is elementary: the costs of an order and of its reverse add up to exactly $W$. With partial recovery this identity can fail, because part of the injected cash survives default and travels on through other defaulting banks. The record duality keeps track of these payments and gives the sharp constant for all $a\in[0,1]$ and $b<1$. We treat the edge $b=1$ directly, which completes the square $[0,1]^2$.

Computing the optimal bailout exactly is hard in related models \cite{EW,JP}. We do not address its complexity here. The bailout behind the bound \eqref{eq:main} is easy to compute (Remark~\ref{rem:algo}).

\subsection{Organization}
Section~\ref{sec:model} defines the model and shows why the least fixed point, the zero diagonal and balance matter. Section~\ref{sec:order} reduces the problem to order programs. Section~\ref{sec:records} proves the record formula, and Section~\ref{sec:pairs} the reverse-pair inequality. Section~\ref{sec:sharp} treats sharpness and the edge $b=1$, and Section~\ref{sec:net} treats netting. Section~\ref{sec:open} admits outside assets and outside creditors and proves Theorem~\ref{thm:open}. Section~\ref{sec:verify} describes the Lean formalization and the numerical checks.

\section{The model}\label{sec:model}

\subsection{Networks}
There are $n$ banks. Bank $i$ owes $L_{ij}\ge0$ to bank $j$, and $L_{ii}=0$. The network is \emph{balanced}: each bank's debts equal its claims. Put
\[
  w_i=\sum_jL_{ij}=\sum_jL_{ji},\qquad W=\sum_iw_i>0 .
\]
A bank with $w_i=0$ has no debts and no claims. It is always solvent and never needs help, so we discard such banks and assume $w_i>0$ for all $i$. Let
\[
  P_{ij}=L_{ij}/w_i,\qquad Q=P\T,\qquad \mu=w/W .
\]
The matrix $P$ is stochastic. Balance says that $Qw=w$, or equivalently that $\mu$ is a stationary distribution of $P$. We do not assume that the network is connected.

\subsection{Clearing}
Banks have no outside assets except an injection $s\in\R^n_{\ge0}$. Given payments $p\in[0,w]=\prod_i[0,w_i]$, bank $i$ receives $(Qp)_i$ from other banks and has funds $s_i+(Qp)_i$. The Rogers--Veraart clearing operator is
\begin{equation}\label{eq:Phi}
  \Phi_s(p)_i=
  \begin{cases}
    w_i & \text{if } s_i+(Qp)_i\ge w_i,\\
    a\,s_i+b\,(Qp)_i & \text{otherwise.}
  \end{cases}
\end{equation}
Three conventions are built into \eqref{eq:Phi}. A bank whose funds exactly equal its debts is solvent. Injected cash is an outside asset of the bank that receives it, so if that bank still defaults, the cash suffers the haircut $a$. Interbank receipts suffer the haircut $b$.

Since $a,b\le1$, a defaulting bank pays at most its funds, which are less than $w_i$. Hence $\Phi_s$ maps $[0,w]$ into itself and is nondecreasing, even across the jump at the default threshold. By Tarski's theorem \cite{Tarski} it has a least and a greatest fixed point.

\begin{definition}\label{def:clears}
The injection $s\ge0$ \emph{clears} the network if the least fixed point of $\Phi_s$ is $w$. The bailout cost is
\[
  B(L)=\inf\Bigl\{\sum_is_i:\ s\ge0\text{ clears}\Bigr\}.
\]
\end{definition}

Since $w$ is the top of the box $[0,w]$ and $\Phi_s(w)=w$ for every $s\ge0$, the injection $s$ clears if and only if $w$ is the \emph{only} fixed point in the box.

\begin{remark}[Why the least fixed point]\label{rem:least}
The choice of the least fixed point is essential. By balance, $\Phi_0(w)=w$, so the \emph{greatest} fixed point is already $w$ without any injection. If the best clearing outcome could be selected for free, the cost would be $0$ for every balanced network and there would be nothing to study. At the same time $\Phi_0(0)=0$, since every bank then has funds $0<w_i$. Without an injection, universal default is always a second outcome. The bailout removes this self-fulfilling default and every partial version of it.
\end{remark}

\begin{example}[Zero diagonal is necessary]\label{ex:loop}
Consider one bank that owes one unit to itself. If it defaults, its payment satisfies $p=as+bp$, so $p=as/(1-b)$ for $b<1$. Default is ruled out exactly when $s+p\ge1$. The cost is therefore
\[
  \frac BW=\frac{1-b}{1-b+a}.
\]
At $(a,b)=(\frac25,\frac35)$ this equals $\frac12$, whereas $c(\frac25,\frac35)=\frac4{11}<\frac12$. Theorem~\ref{thm:main} is false without the hypothesis $L_{ii}=0$. In the proof the hypothesis guarantees that the walk $X_t$ never stays put.
\end{example}

\begin{remark}[Balance]
Balance is needed as well. If bank $1$ owes one unit to bank $2$ and there are no other debts, then bank $1$ has no receipts and pays in full only if $s_1\ge1$. The least injection that secures full payment equals $W$, for all $a,b$.
\end{remark}

\section{Order programs}\label{sec:order}

Throughout this section $b<1$. Fix an order $\pi$ and relabel the banks so that it is $1,2,\dots,n$. Put $D_i=\{i,\dots,n\}$, let $Q_i$ be the restriction of $Q$ to $D_i\times D_i$, and set
\[
  T_i=(I-bQ_i)^{-1}=\sum_{k\ge0}b^kQ_i^k .
\]
Here and below $0^0=1$. The series converges and $T_i\ge0$, because $Q_i\ge0$ has column sums at most $1$ and $b<1$. We keep the original labels $i,\dots,n$ for the rows and columns of $Q_i$ and $T_i$.

\subsection{The linear program}
Suppose that banks $1,\dots,i-1$ pay in full and that all banks in $D_i$ are treated as defaulting. Let $p^{(i)}\in\R^{D_i}$ be the resulting payments, that is, the solution of
\begin{equation}\label{eq:pi}
  p=a\,s_{D_i}+b\,(e^{(i)}+Q_i\,p),\qquad e^{(i)}_j=\sum_{k<i}L_{kj}\quad(j\in D_i).
\end{equation}
By balance $w_{D_i}=e^{(i)}+Q_iw_{D_i}$. Subtracting \eqref{eq:pi} shows that the shortfall $x^{(i)}=w_{D_i}-p^{(i)}$ satisfies $x^{(i)}=(1-b)w_{D_i}-a\,s_{D_i}+bQ_ix^{(i)}$, so
\begin{equation}\label{eq:short}
  x^{(i)}=T_i\bigl((1-b)w_{D_i}-a\,s_{D_i}\bigr).
\end{equation}
Bank $i$ passes the solvency test at these payments if and only if $s_i\ge(Q_ix^{(i)})_i$. Define the upper triangular matrix $H$ by
\begin{equation}\label{eq:H}
  H_{ij}=\sum_{k\ge1}b^{k-1}(Q_i^k)_{ij}\quad(j\ge i),\qquad H_{ij}=0\quad(j<i).
\end{equation}
For $j\ge i$ this is the $(i,j)$ entry of $Q_iT_i$. With
\begin{equation}\label{eq:Ah}
  A=I+aH,\qquad h=(1-b)Hw,
\end{equation}
the $n$ tests together read $As\ge h$. The \emph{order program} and its value are
\begin{equation}\label{eq:LP}
  B_\pi=\min\{\one\T s:\ s\ge0,\ As\ge h\}.
\end{equation}
Since $A$ is upper triangular with $A_{ii}\ge1$, it is invertible. Put $s^*=A^{-1}h$.

\begin{lemma}\label{lem:primal}
We have $s^*\ge0$. For $s=s^*$ and every $i$, the payments $p^{(i)}$ satisfy $0\le p^{(i)}\le w_{D_i}$, and bank $i$ passes its test with equality.
\end{lemma}

\begin{proof}
Equality in the tests is the definition of $s^*$. We prove the other claims by backward induction on $i$. Assume that $s^*_j\ge0$ for all $j>i$ and that $0\le p^{(i+1)}\le w$ on $D_{i+1}$. For $i=n$ this is vacuous.

For $z\ge0$, let $q(z)$ be the payments on $D_{i+1}$ when banks $1,\dots,i-1$ pay in full, bank $i$ pays $z$, and all banks in $D_{i+1}$ follow the default rule. Since $T_{i+1}\ge0$ and $s^*_j\ge0$ for $j>i$, the vector $q(z)$ is affine and nondecreasing in $z$, and nonnegative. Moreover $q(w_i)=p^{(i+1)}$, so $0\le q(z)\le w$ on $D_{i+1}$ for $z\in[0,w_i]$. Let $m(z)$ be the interbank receipts of bank $i$ under these payments. They do not depend on $z$ directly, since $L_{ii}=0$, and
\[
  0\le m(z)\le\sum_jL_{ji}=w_i\qquad\text{for }0\le z\le w_i .
\]

First set $s_i=0$. The function $z\mapsto b\,m(z)-z$ is nonnegative at $z=0$ and nonpositive at $z=w_i$, so it has a zero $z_0\in[0,w_i]$. This zero is unique because $I-bQ_i$ is invertible, and $z_0$ is the payment $p^{(i)}_i$ that belongs to $s_i=0$. The excess of funds over debts in the test is $m(z_0)-w_i\le0$. As a function of $s_i$ this excess equals $(As-h)_i$, which is affine with slope $A_{ii}>0$. It vanishes at $s_i=s^*_i$, so $s_i^*\ge0$.

Now set $s_i=s_i^*$. Then $p^{(i)}=T_i(a\,s^*_{D_i}+b\,e^{(i)})\ge0$. Put $z=p^{(i)}_i\ge0$. The later payments $q(z)$ are nonnegative, so $m(z)\ge0$. Equality in the test says that $s^*_i+m(z)=w_i$. Therefore
\[
  z=a\,s^*_i+b\,m(z)\le\max(a,b)\,\bigl(s_i^*+m(z)\bigr)=\max(a,b)\,w_i\le w_i .
\]
It follows that $q(z)\le q(w_i)=p^{(i+1)}\le w$ on $D_{i+1}$, so $0\le p^{(i)}\le w_{D_i}$.
\end{proof}

\begin{lemma}\label{lem:clears}
The injection $s^*$ clears the network.
\end{lemma}

\begin{proof}
Let $p\in[0,w]$ be any fixed point of $\Phi_{s^*}$. We show by induction on $i$ that $p_i=w_i$. Suppose that $p_j=w_j$ for all $j<i$, and put $r=p_{D_i}-p^{(i)}$. Let $S$ be the set of banks in $D_i$ that pass the solvency test under $p$, and let $F=D_i\setminus S$. For $j\in S$ we have $p_j=w_j$, so $r_j\ge0$ by Lemma~\ref{lem:primal}. For $j\in F$ both $p$ and $p^{(i)}$ satisfy the default equation at $j$. Subtracting gives
\[
  r_F=b\,Q_{FF}\,r_F+b\,Q_{FS}\,r_S,\qquad\text{so}\qquad r_F=(I-bQ_{FF})^{-1}\,b\,Q_{FS}\,r_S\ge0 .
\]
Hence bank $i$ has at least as much under $p$ as under $p^{(i)}$, where its funds are exactly $w_i$. It passes the test, and $p_i=w_i$.
\end{proof}

The injection $s^*$ puts every bank exactly on the solvency threshold at its own test. The proof uses only the weak inequality in \eqref{eq:Phi}. It needs neither continuity of $\Phi_s$ nor convergence of iterates.

\begin{lemma}\label{lem:converse}
If $s\ge0$ clears the network, then $s$ is feasible for the order program of some order.
\end{lemma}

\begin{proof}
Build the order greedily. Suppose that the banks in a set $S$, initially empty, have been placed, and let $D\ne\emptyset$ be its complement. Let the banks in $S$ pay in full and treat all banks in $D$ as defaulting, with payments $p_D\ge0$. We claim that some bank in $D$ passes the solvency test at these payments. Suppose not. Then each $j\in D$ has funds below $w_j$, and since $a,b\le1$ it pays at most its funds. Hence $p_j<w_j$. Let $v=(w_S,p_D)$. By assumption $\Phi_s(v)_j=p_j=v_j$ for $j\in D$, and $\Phi_s(v)_j\le w_j=v_j$ for $j\in S$. So $\Phi_s(v)\le v$, and by monotonicity $\Phi_s$ maps the box $[0,v]$ into itself. By Tarski's theorem it has a fixed point there. This fixed point is not $w$, which contradicts the assumption that $s$ clears.

Place a bank that passes, add it to $S$, and repeat. The test that it passed is the corresponding row of $As\ge h$ for the order being built.
\end{proof}

A general feasible point of an order program need not clear. For example, let $L_{12}=L_{13}=L_{21}=L_{31}=1$ and $(a,b)=(1,0)$. Then $s=(0,2,0)$ is feasible for the order $(1,2,3)$, but $(0,1,0)$ is a fixed point of $\Phi_s$. The first test counts a payment of $2$ by bank~$2$, which exceeds its debt. This causes no difficulty, since the optimal point $s^*$ clears. We prove its optimality in the next section, and record the consequence here.

\begin{theorem}\label{thm:orders}
Let $b<1$. For every order $\pi$, the vector $s^*$ is an optimal solution of \eqref{eq:LP}, so $B_\pi=\one\T s^*$. Moreover $B(L)=\min_\pi B_\pi$, and the infimum in Definition~\ref{def:clears} is attained.
\end{theorem}

\begin{proof}
Optimality is Proposition~\ref{prop:dual} below. By Lemma~\ref{lem:clears} we then have $B(L)\le B_\pi$ for every $\pi$. By Lemma~\ref{lem:converse} every clearing $s$ satisfies $\one\T s\ge B_\pi$ for some $\pi$.
\end{proof}

\begin{remark}[Zero recovery]\label{rem:zero}
Let $a=b=0$. Then $H_{ij}=Q_{ij}$ for $j>i$, so $s^*_i=\sum_{j>i}L_{ji}$ and
\[
  B_\pi=\sum_{i<j}L_{ji}
\]
is the total debt owed by later banks to earlier ones. Hence $B(L)$ is the least weight of a feedback arc set of the debt graph. Each debt is counted in exactly one of $B_\pi$ and $B_{\pi^{\rev}}$, so $B_\pi+B_{\pi^{\rev}}=W$ and $B(L)\le W/2$. This is the one-half bound in the regime of \cite{JP}.
\end{remark}

\begin{remark}[Computation]\label{rem:algo}
The matrices $T_n,T_{n-1},\dots,T_1$ can be updated by bordering, at a cost of $O(n^2)$ operations per step. For one order, $H$ and $s^*$ thus take $O(n^3)$ arithmetic operations. By \eqref{eq:main}, the cheaper of the two injections computed for any order and its reverse clears the network at a cost of at most $c(a,b)\,W$.
\end{remark}

\section{Record duality}\label{sec:records}

We keep $b<1$ and the relabeling $\pi=(1,\dots,n)$. Let $X_0,X_1,\dots$ be the Markov chain with transition matrix $P$. It moves from a debtor to one of its creditors. Write $\E_j$ for expectation given $X_0=j$ and $\E_\mu$ for expectation when $X_0\sim\mu$.

\begin{definition}
A time $k\ge1$ is a \emph{minus record} if $X_k\le\min_{0\le j<k}X_j$, and a \emph{plus record} if $X_k\ge\max_{0\le j<k}X_j$. Ties count. Let $\tau_1<\tau_2<\cdots$ be the times of the minus records. Put $r=b-a$ and define the \emph{minus score}
\begin{equation}\label{eq:score}
  F^-=\sum_{m\ge1}r^{m-1}\,b^{\tau_m-m},
\end{equation}
where records that do not occur contribute nothing. The \emph{plus score} $F^+$ is defined in the same way from the plus records.
\end{definition}

Before each scored record, every step that is not a record contributes a factor $b$, and every earlier record contributes a factor $r$. Figure~\ref{fig:records} shows an example.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.12cm,y=0.5cm,>=Stealth,font=\small]
  \draw[->,gray] (-0.35,0.2)--(9.6,0.2) node[right,black]{$k$};
  \draw[->,gray] (-0.35,0.2)--(-0.35,8.1) node[above,black]{position of $X_k$};
  \foreach \k in {0,...,9} {\draw[gray] (\k,0.2)--(\k,0.02) node[below,black]{\k};}
  \foreach \y in {1,...,7} {\draw[gray] (-0.35,\y)--(-0.42,\y) node[left,black]{\footnotesize\y};}
  \draw[red!70!black,dashed,thick] (0,4)--(1,4)--(1,6)--(4,6)--(4,7)--(9.3,7);
  \draw[blue!65!black,densely dotted,very thick] (0,4)--(2,4)--(2,3)--(5,3)--(5,2)--(8,2)--(8,1)--(9.3,1);
  \draw[gray!70!black] (0,4)--(1,6)--(2,3)--(3,5)--(4,7)--(5,2)--(6,4)--(7,7)--(8,1)--(9,3);
  \foreach \k/\y in {0/4,3/5,6/4,9/3} {\filldraw[fill=white,draw=gray!70!black] (\k,\y) circle[radius=2.2pt];}
  \foreach \k/\y in {2/3,5/2,8/1} {\filldraw[blue!65!black] (\k,\y) circle[radius=3pt];}
  \foreach \k/\y in {1/6,4/7,7/7} {\filldraw[red!70!black] ($(\k,\y)+(-3pt,-3pt)$) rectangle ($(\k,\y)+(3pt,3pt)$);}
  \node[red!70!black,above] at (8.6,7.05) {running maximum};
  \node[blue!65!black,below] at (6.4,1.95) {running minimum};
  \node[left,red!70!black] at (-0.35,-1.9) {plus};
  \node[left,blue!65!black] at (-0.35,-3.0) {minus};
  \foreach \k/\t in {1/$1$,4/$r\,b^{2}$,7/$r^{2}b^{4}$} {\node[red!70!black] at (\k,-1.9) {\t};}
  \foreach \k/\t in {2/$b$,5/$r\,b^{3}$,8/$r^{2}b^{5}$} {\node[blue!65!black] at (\k,-3.0) {\t};}
\end{tikzpicture}
\caption{Two record processes on one payment walk. Squares are plus records and disks are minus records. The tie at $k=7$ counts as a plus record. The rows below give the contributions to the two scores, where $r=b-a$. For this path $F^+=1+rb^2+r^2b^4$ and $F^-=b+rb^3+r^2b^5$ through time $9$. Reversing the bailout order turns the picture upside down and exchanges the scores.}\label{fig:records}
\end{figure}

\begin{lemma}\label{lem:score}
The series \eqref{eq:score} converges, and $0\le aF^-\le1$. If $a\ge b$, then also $0\le F^-\le1$.
\end{lemma}

\begin{proof}
If $r\ge0$, then $0\le F^-\le\sum_{m\ge1}r^{m-1}=1/(1-b+a)$, and $a\le1-b+a$. If $r\le0$, then $|r|=a-b\le1$. The terms alternate in sign, and their magnitudes $|r|^{m-1}b^{\tau_m-m}$ are nonincreasing because $\tau_m-m$ is nondecreasing. All partial sums therefore lie in $[0,1]$. The series converges absolutely if $|r|<1$. The only other case is $a=1$, $b=0$. Then the $m$th term vanishes unless $\tau_m=m$, that is, unless the walk moves strictly down at each of its first $m$ steps. This is impossible for $m\ge n$, so the sum is finite.
\end{proof}

\begin{proposition}\label{prop:dual}
Let $f_j=\E_jF^-$ and $y=\one-af$. Then $y\ge0$, $A\T y=\one$ and $H\T y=f$. Consequently $s^*$ is optimal for \eqref{eq:LP}, and
\begin{equation}\label{eq:cost}
  \frac{B_\pi}W=(1-b)\,\E_\mu F^- .
\end{equation}
\end{proposition}

\begin{proof}
Let $K_{ji}=\E_j\bigl[b^{\tau_1-1}\ind{\tau_1<\infty,\,X_{\tau_1}=i}\bigr]$. This is a nonnegative matrix with row sums at most $1$. We first show that
\begin{equation}\label{eq:HK}
  H\T=\sum_{m\ge1}b^{m-1}K^m=K(I-bK)^{-1}.
\end{equation}
By \eqref{eq:H}, for $j\ge i$,
\[
  (H\T)_{ji}=\sum_{k\ge1}b^{k-1}\,\Prob_j\bigl(X_k=i,\ X_0,\dots,X_k\in D_i\bigr).
\]
A path that ends at $X_k=i$ stays in $D_i$ if and only if $k$ is a minus record. If $j<i$, a walk from $j$ has no minus record at $i$, in agreement with $(H\T)_{ji}=0$. So $(H\T)_{ji}$ is the expectation under $\E_j$ of the sum of $b^{\tau_m-1}$ over all $m$ with $X_{\tau_m}=i$. At a weak minus record the running minimum equals the current state, so the walk restarts there by the strong Markov property. With $\tau_0=0$ we have $b^{\tau_m-1}=b^{m-1}\prod_{l=1}^mb^{\tau_l-\tau_{l-1}-1}$. The $m$th record therefore contributes $b^{m-1}(K^m)_{ji}$, which proves \eqref{eq:HK}.

In the same way $\E_j[r^{m-1}b^{\tau_m-m}]=r^{m-1}(K^m\one)_j$. Summing over $m$ gives $f=\sum_{m\ge1}r^{m-1}K^m\one$, and hence
\[
  (I-rK)f=K\one .
\]
The interchange of sum and expectation is justified by absolute convergence if $|r|<1$. In the case $a=1$, $b=0$ the matrix $K$ is strictly lower triangular, because $P$ has zero diagonal, and the sum is finite.

By \eqref{eq:HK}, $I+aH\T=(I-bK+aK)(I-bK)^{-1}=(I-rK)(I-bK)^{-1}$. This matrix equals $A\T$ and is invertible, so $I-rK$ is invertible. Since all these matrices commute,
\[
  (I+aH\T)f=(I-bK)^{-1}(I-rK)f=(I-bK)^{-1}K\one=H\T\one .
\]
Therefore $A\T y=\one+aH\T\one-a(I+aH\T)f=\one$ and $H\T y=H\T\one-aH\T f=f$. Lemma~\ref{lem:score} gives $y\ge0$.

For every feasible $s$ we now have $\one\T s=y\T As\ge y\T h$, with equality for $s=s^*$. Since $s^*\ge0$ by Lemma~\ref{lem:primal}, it is optimal. Finally
\[
  B_\pi=y\T h=(1-b)\,y\T Hw=(1-b)\,f\T w=(1-b)\,W\,\E_\mu F^-.\qedhere
\]
\end{proof}

Reversing the order exchanges minima and maxima and leaves the chain unchanged. Hence
\begin{equation}\label{eq:pair}
  \frac{B_\pi+B_{\pi^{\rev}}}W=(1-b)\,\E_\mu\bigl[F^-+F^+\bigr],
\end{equation}
where both scores are computed on the same walk.

\section{The reverse-pair inequality}\label{sec:pairs}

\begin{theorem}\label{thm:pairs}
For $0\le a\le1$ and $0\le b<1$,
\begin{equation}\label{eq:pairs}
  \E_\mu\bigl[F^-+F^+\bigr]\le\frac{1+b}{1-b(b-a)} .
\end{equation}
\end{theorem}

Multiplying \eqref{eq:pairs} by $1-b$ and using \eqref{eq:pair} gives \eqref{eq:main}. The two cases of the proof are different in nature.

\subsection{The case \texorpdfstring{$a\le b$}{a <= b}: a pathwise bound}
Here \eqref{eq:pairs} holds for every path with $X_1\ne X_0$, without the expectation. If $b=0$, then $a=0$ and only a record at time $1$ scores. Exactly one of the two directions has one, so $F^-+F^+=1$, as required.

Let $b>0$ and $q=r/b\in[0,1]$. The $m$th record of a given kind, at time $k$, contributes $r^{m-1}b^{k-m}=b^{k-1}q^{m-1}$. A time that is both a minus and a plus record would force $X_0=X_1=\dots=X_k$, which is excluded. So each time carries at most one record. Let $R_k\in\{0,1,q,q^2,\dots\}$ be the undiscounted reward $q^{m-1}$ collected at time $k$, with $R_k=0$ if there is no record, and let $C_k=R_1+\dots+R_k$.

The rewards of each kind are collected in the order $1,q,q^2,\dots$. After $k$ steps at most $k$ rewards have been collected, so $C_k\le U_k$, where $U_k$ is the sum of the $k$ largest entries of the combined list $1,1,q,q,q^2,q^2,\dots$. Since $C_k\le k$ and $b<1$, we have $b^kC_k\to0$, and likewise $b^kU_k\to0$. Summation by parts gives
\begin{equation}\label{eq:parts}
  F^-+F^+=\sum_{k\ge1}b^{k-1}R_k=(1-b)\sum_{k\ge1}b^{k-1}C_k\le(1-b)\sum_{k\ge1}b^{k-1}U_k .
\end{equation}
Undoing the summation by parts on the right, we obtain
\[
  F^-+F^+\le1+b+qb^2+qb^3+q^2b^4+\cdots=\frac{1+b}{1-qb^2}=\frac{1+b}{1-br}.
\]

\subsection{The case \texorpdfstring{$a>b$}{a > b}: a stationary bound}
Put $d=a-b=-r$. Then $0<d\le1-b$. For $t\ge0$ and a sign $\sigma\in\{-,+\}$, let $F^\sigma_t$ be the score of sign $\sigma$ of the restarted walk $X_t,X_{t+1},\dots$. By Lemma~\ref{lem:score}, $F_t^\sigma\in[0,1]$. If the first record of sign $\sigma$ after the restart comes $k$ steps later, then
\begin{equation}\label{eq:restart}
  F^\sigma_t=b^{k-1}\bigl(1-d\,F^\sigma_{t+k}\bigr),
\end{equation}
and $F^\sigma_t=0$ if there is no such record.

Since $L_{ii}=0$, we have $X_{t+1}\ne X_t$. Let $\sigma_t$ be the direction of the step from $X_t$ to $X_{t+1}$, and set
\[
  A_t=F_t^{\sigma_t},\qquad C_t=F_t^{-\sigma_t}.
\]
These are scores and are unrelated to the matrix $A$ and the sums $C_k$ above.

\begin{lemma}\label{lem:edge}
For every $t$,
\begin{equation}\label{eq:edge}
  A_t=1-d\,F^{\sigma_t}_{t+1}\ \ge\ 1-d\ \ge\ b\ \ge\ C_t
  \qquad\text{and}\qquad
  C_t\le b\,F^{-\sigma_t}_{t+1}.
\end{equation}
\end{lemma}

\begin{proof}
The first step is a record of sign $\sigma_t$, so \eqref{eq:restart} with $k=1$ gives the formula for $A_t$. The inequality $1-d\ge b$ is $a\le1$. A record of sign $-\sigma_t$ needs at least two steps, so $C_t\le b$ by \eqref{eq:restart}.

For the last claim, suppose that the first record of sign $-\sigma_t$ of the walk restarted at $t$ occurs at time $t+1+\ell'$, where $\ell'\ge1$. If it never occurs, then $C_t=0$ and we are done. The walk restarted at $t+1$ has an easier threshold to reach in direction $-\sigma_t$. Its first record of that sign is therefore at some time $t+1+\ell$ with $1\le\ell\le\ell'$. If $\ell=\ell'$, then \eqref{eq:restart} gives
\[
  C_t=b^{\ell}\bigl(1-dF^{-\sigma_t}_{t+1+\ell}\bigr)=b\,F^{-\sigma_t}_{t+1}.
\]
If $\ell<\ell'$, then
\[
  b\,F_{t+1}^{-\sigma_t}\ge b\cdot b^{\ell-1}(1-d)\ge b^{\ell+1}\ge b^{\ell'}\ge C_t .\qedhere
\]
\end{proof}

Start the walk from $\mu$. The process is stationary, so $A_*=\E_\mu A_t$ and $C_*=\E_\mu C_t$ do not depend on $t$. \emph{This is the only place in the proof of Theorem~\ref{thm:pairs} where stationarity is used, and for $b>0$ it cannot be avoided} (Example~\ref{ex:path}). Put
\begin{equation}\label{eq:E}
  G_{t+1}=\ind{\sigma_t=\sigma_{t+1}}\,(A_{t+1}-C_{t+1}),\qquad \mathcal E=\E_\mu G_{t+1}\ge0 .
\end{equation}
Then $F_{t+1}^{\sigma_t}=C_{t+1}+G_{t+1}$ and $F_{t+1}^{-\sigma_t}=A_{t+1}-G_{t+1}$. We take expectations in \eqref{eq:edge} and use $\E_\mu A_{t+1}=\E_\mu A_t$ and $\E_\mu C_{t+1}=\E_\mu C_t$. This gives
\[
  A_*=1-d\,(C_*+\mathcal E),\qquad C_*\le b\,(A_*-\mathcal E).
\]
Eliminating $A_*$ yields $(1+bd)\,C_*\le b\,[1-(1+d)\,\mathcal E]$. Since $1-d\ge0$, we may insert this bound into $A_*+C_*=1-d\,\mathcal E+(1-d)\,C_*$ and obtain
\begin{equation}\label{eq:agg}
  \E_\mu\bigl[F^-+F^+\bigr]=A_*+C_*\ \le\ \frac{1+b-(b+d)\,\mathcal E}{1+bd}\ \le\ \frac{1+b}{1+bd}.
\end{equation}
As $1+bd=1-b(b-a)$, this proves Theorem~\ref{thm:pairs}. \qed

\begin{example}[No pathwise bound for $a>b>0$]\label{ex:path}
Let $a=1$ and $b=\frac12$, so that $r=-\frac12$, and consider a walk that visits the positions
\[
  2,\,4,\,1,\,2,\,3,\,2,\,3,\,2,\,3,\dots
\]
Its only plus record is at time $1$, so $F^+=1$. Its only minus record is at time $2$, so $F^-=b=\frac12$. Hence
\[
  F^-+F^+=\tfrac32>\tfrac65=\frac{1+b}{1+bd}.
\]
Any finite initial segment of this path has positive probability in the complete network on four banks. The same path gives $F^-+F^+=1+b>(1+b)/(1+bd)$ whenever $a>b>0$. Thus \eqref{eq:agg} is a statement about stationary averages, whereas the bound for $a\le b$ holds on every path. For $b=0$ the bound is pathwise too: only the direction of the first step can score, so $F^-+F^+\le1$.
\end{example}

\section{Sharpness and the edge \texorpdfstring{$b=1$}{b = 1}}\label{sec:sharp}

\subsection{Two banks}
\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth,font=\small,
  bank/.style={circle,draw=black!75,thick,minimum size=8.5mm,inner sep=0pt},
  seed/.style={bank,fill=blue!12}]
  \begin{scope}
    \node[seed] (u) at (-1.35,0.75) {1};
    \node[bank] (v) at (1.35,0.75) {2};
    \draw[->,thick] (u) to[bend left=28] node[above]{1} (v);
    \draw[->,thick] (v) to[bend left=28] node[below]{1} (u);
    \draw[->,blue!65!black,thick] (-2.75,0.75)--(u) node[midway,above]{$s_1$};
    \node at (0,-1.25) {$\dfrac BW=\dfrac{1-b^2}{2(1-b^2+ab)}$};
    \node at (0,-2.25) {(a) reciprocal pair, $W=2$};
  \end{scope}
  \begin{scope}[xshift=7.6cm]
    \node[seed] (x) at (-1.3,0) {1};
    \node[bank] (y) at (0,1.85) {2};
    \node[bank] (z) at (1.3,0) {3};
    \draw[->,thick] (x)--node[left]{1} (y);
    \draw[->,thick] (y)--node[right]{1} (z);
    \draw[->,thick] (z)--node[below]{1} (x);
    \draw[->,blue!65!black,thick] (-2.7,0)--(x) node[midway,above]{$s_1$};
    \node at (0,-1.25) {$\dfrac BW=\dfrac{1-b^3}{3(1-b^3+ab^2)}$};
    \node at (0,-2.25) {(b) netted triangle, $W=3$};
  \end{scope}
\end{tikzpicture}
\caption{(a) The extremal network of Theorem~\ref{thm:main}. (b) The smallest network without reciprocal debts. An arrow points from debtor to creditor. In both cases it is optimal to inject into one bank only. The ratios shown are for $b<1$. At $(a,b)=(0,1)$ the ratios of these two networks are $\frac12$ and $\frac13$ (Proposition~\ref{prop:bone}), and these are the exact unrestricted and netted constants.}\label{fig:nets}
\end{figure}
Let $L_{12}=L_{21}=1$, so $W=2$, and let $b<1$. For the order $(1,2)$,
\[
  H=\frac1{1-b^2}\begin{pmatrix}b&1\\0&0\end{pmatrix},\qquad
  h=\begin{pmatrix}1\\0\end{pmatrix},\qquad
  s^*=\begin{pmatrix}\dfrac{1-b^2}{1-b^2+ab}\\[2mm]0\end{pmatrix}.
\]
By symmetry the reversed order has the same cost. By Theorem~\ref{thm:orders} this cost is $B(L)$, so $B(L)/W=c(a,b)$. Together with \eqref{eq:main} this proves \eqref{eq:const} for $b<1$. Figure~\ref{fig:nets}(a) shows the network.

\subsection{Components}
In a balanced network no debt joins two different strongly connected components. Indeed, a source component of the condensation has no incoming debt from outside, so by balance it has no outgoing debt either. Remove it and repeat. Every component is thus a balanced network in its own right. Since $w_i>0$ and $L_{ii}=0$, it has at least two banks.

\subsection{Full interbank recovery}
Let $b=1$. The matrix $I-Q$ is singular, and the order program is not defined. We argue with fixed points directly.

\begin{lemma}\label{lem:bone}
Let $b=1$, let $p\in[0,w]$ be a fixed point of $\Phi_s$, and let $x=w-p$. Then $x=Qx$, and $a\,s_i=0$ for every defaulting bank $i$. In each strongly connected component either all banks pay in full or none does.
\end{lemma}

\begin{proof}
A solvent bank has $x_i=0\le(Qx)_i$. A defaulting bank has $p_i=as_i+(Qp)_i$, and $w=Qw$, so $x_i=(Qx)_i-as_i$. Thus $x\le Qx$. The columns of $Q$ sum to $1$, so $\one\T Qx=\one\T x$, and therefore $x=Qx$. This forces $as_i=0$ at every defaulting bank. If $x_i=0$, then $\sum_jP_{ji}x_j=0$, so $x_j=0$ for every debtor $j$ of $i$. Repeating this along paths covers the whole component. Finally, a bank pays in full exactly when $x_i=0$.
\end{proof}

\begin{proposition}\label{prop:bone}
Let $b=1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $a>0$, then $B(L)=0$, and the infimum is not attained.
\item If $a=0$, then $B(L)=\sum_U\min_{i\in U}w_i$, where $U$ runs over the strongly connected components. The infimum is attained, and $B(L)\le W/2$ with equality for the reciprocal pair.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Inject $\varepsilon>0$ into one bank of each component. By Lemma~\ref{lem:bone} these banks cannot default, and so no bank does. The total cost is at most $n\varepsilon$, and $\varepsilon$ is arbitrary. The injection $s=0$ does not clear, by Remark~\ref{rem:least}.

(ii) If $s_i<w_i$ for all $i$ in a component $U$, let the banks in $U$ pay $0$ and all others pay in full. This is a fixed point, since each bank in $U$ has funds $s_i<w_i$ and pays $0\cdot s_i+0=0$. So a clearing injection has $s_i\ge w_i$ for some $i$ in each component. Conversely, such a bank is solvent under every fixed point, and Lemma~\ref{lem:bone} makes its whole component solvent. Since every component has at least two banks, $\min_{i\in U}w_i\le\frac12\sum_{i\in U}w_i$.
\end{proof}

This completes the proof of Theorem~\ref{thm:main}. \qed

\begin{remark}
The formula for $b<1$ has no limit at the corner $(0,1)$, so the value $c(0,1)=\frac12$ has to be computed from the model. If $b\uparrow1$ with $a=\theta(1-b)$, then $c(a,b)\to1/(2+\theta)$. Every value in $(0,\frac12]$ therefore arises along some path to the corner.
\end{remark}

\section{Bilateral netting}\label{sec:net}

We now prove Theorem~\ref{thm:net}. Call a network \emph{netted} if $L_{ij}L_{ji}=0$ for all $i,j$. For a netted network $X_t$, $X_{t+1}$ and $X_{t+2}$ are always distinct, and every strongly connected component has at least three banks.

For $b=1$ and $a>0$, Proposition~\ref{prop:bone}(i) gives $\cnet(a,1)=0$. For $b=1$ and $a=0$, part (ii) gives $B(L)\le W/3$, since the minimum of at least three numbers is at most a third of their sum. The directed triangle with unit debts attains this bound. This proves Theorem~\ref{thm:net}(iii). From now on $b<1$.

\subsection{The triangle}\label{sec:triangle}
Let $L_{12}=L_{23}=L_{31}=1$. Consider the first test of any order, at bank $i$ say, where $D_1$ contains all banks. By \eqref{eq:H} the coefficients of $s$ in this test at bank $i$, at its debtor, and at the debtor of its debtor are
\[
  1+\frac{ab^2}{1-b^3},\qquad \frac a{1-b^3},\qquad \frac{ab}{1-b^3},
\]
and the right-hand side is $h_1=(1-b)(1+b+b^2)/(1-b^3)=1$. The first coefficient is the largest, because $1-b^3\ge1-b^2\ge a(1-b^2)$. So every clearing injection has
\[
  \one\T s\ge\frac{1-b^3}{1-b^3+ab^2}.
\]
Injecting exactly this amount into bank $i$ and testing the banks in the order of the cycle satisfies the order program, since each later bank receives its full claim. Hence $B(L)/W=(1-b^3)/(3(1-b^3+ab^2))$, which is one lower bound in \eqref{eq:netbounds}.

\subsection{Independent ranks}\label{sec:indep}
The function $D$ is the cost of an order when the walk visits independent uniform positions. Let $U_0,U_1,\dots$ be independent and uniform on $[0,1]$, define $F^-$ from this sequence, and put $g(x)=\E[F^-\mid U_0=x]$. The first minus record follows a run of values above $x$, each contributing a factor $b$. Hence
\[
  g(x)=\sum_{k\ge0}\bigl(b(1-x)\bigr)^k\int_0^x\bigl[1+(b-a)g(y)\bigr]\dd y,
\]
that is, $(1-b+bx)\,g(x)=\int_0^x[1+(b-a)g(y)]\dd y$. Differentiating gives $(1-b+bx)\,g'(x)=1-a\,g(x)$ with $g(0)=0$. The solution is $g(x)=\int_0^{J_b(x)}e^{-av}\dd v$, so
\[
  (1-b)\,\E F^-=(1-b)\int_0^1g(x)\dd x=D(a,b).
\]
For $ab>0$ and $a\ne b$ integration gives
\[
  D(a,b)=\frac{(1-b)\bigl[1-a-(1-b)^{a/b}\bigr]}{a(b-a)} .
\]
The other cases follow by continuity. For example, $D(0,0)=\frac12$ and $D(a,0)=(a-1+e^{-a})/a^2$ for $a>0$.

\begin{proposition}\label{prop:tour}
For $b<1$ there are netted networks $L^{(n)}$, for odd $n\to\infty$, with $\min_\pi B_\pi/W\to D(a,b)$. Hence $\cnet(a,b)\ge D(a,b)$.
\end{proposition}

\begin{proof}
\emph{Construction.} Let $n=2N+1$. For each $j\in\{1,\dots,N\}$ choose a sign $\varepsilon_j\in\{\pm1\}$ and put a unit debt from every $i\in\Z/n\Z$ to $i+\varepsilon_jj$. The network is balanced and netted, and $\mu$ is uniform. The matrix $P$ is circulant and is diagonalized by the Fourier basis. For a nonconstant mode $\theta\ne0$ its eigenvalue is
\[
  \lambda_\theta=\frac1N\sum_{j=1}^N\cos\frac{2\pi\theta j}n+\frac{\mathrm i}N\sum_{j=1}^N\varepsilon_j\sin\frac{2\pi\theta j}n
  =-\frac1{2N}+\mathrm i\,\eta_\theta .
\]
Let the signs be independent and fair. Then $\E\,\eta_\theta^4\le3\bigl(\sum_jN^{-2}\bigr)^2=3N^{-2}$. Summing over the $2N$ nonconstant modes gives $\E\max_\theta\eta_\theta^4\le6/N$. So some choice of signs has $\max_{\theta\ne0}|\lambda_\theta|\le\frac1{2N}+(6/N)^{1/4}$. Let $\Pi$ be the matrix with all entries $1/n$. Circulant matrices are normal, so the operator norm of $P-\Pi$ is its largest eigenvalue modulus. Hence $\delta_n:=\|P-\Pi\|_{2\to2}\to0$ for these choices.

\emph{Comparison of paths.} Fix $k$ and $m$. Given any order, split it into $m$ consecutive bins whose sizes differ by at most one. The probability that $X_0,\dots,X_k$ visit a prescribed sequence of bins is
\[
  \langle\one,\ D_0PD_1P\cdots PD_k\one\rangle
\]
in the inner product normalized by $\mu$, where $D_0,\dots,D_k$ are the diagonal indicator matrices of the bins. Replace the factors $P$ by $\Pi$ one at a time. All matrices involved are contractions, so the probability changes by at most $k\,\delta_n$, uniformly over orders. With $\Pi$ in place of $P$ the positions are independent and uniform. For fixed $m$ and $k$, the law of the bin sequence therefore converges, uniformly over orders, to that of $k+1$ independent uniform bins. The latter are pairwise distinct with probability at least $1-\binom{k+1}2/m$, and then they determine all comparisons among $X_0,\dots,X_k$. Let $n\to\infty$ and then $m\to\infty$. The expectation of any bounded function of the relative order of $X_0,\dots,X_k$ converges to its value for independent uniform ranks, uniformly over orders.

\emph{Tails.} The contribution of time $k$ to $F^-$ is at most $\max(b,|b-a|)^{k-1}$ in absolute value. This is summable uniformly over orders unless $(a,b)=(1,0)$. In that case the tail after time $k$ is an alternating sum with nonincreasing terms. It is bounded by the indicator that $X_0,\dots,X_{k+1}$ is nonincreasing, whose probability tends to $1/(k+2)!$ uniformly over orders. So $\E_\mu F^-$ converges to $\int_0^1g$ uniformly over orders, and \eqref{eq:cost} gives the claim.
\end{proof}

\subsection{A matching upper bound for small recovery rates}\label{sec:small}
For large recovery rates $D(a,b)$ is not the netted constant. At $(1,\frac12)$ the triangle gives $\frac7{27}>\frac14=D(1,\frac12)$. For small rates it is.

\begin{proposition}\label{prop:small}
Let $L$ be netted, let $t=\max(a,b)<1$, let $P^*_{ij}=\mu_jP_{ji}/\mu_i$ be the time reversal of $P$, and put
\[
  R=\max_{M\in\{P,P^*\}}\ \sum_i\mu_i\sum_jM_{ij}^2>0 .
\]
Then
\begin{equation}\label{eq:small}
  \frac{B(L)}W\le D(a,b)+(1-b)\,R\,\bigl[V(t)-\tfrac18\bigr].
\end{equation}
\end{proposition}

\begin{proof}
Let $M$ attain the maximum, and let $X$ be the stationary walk. We use three estimates.
\begin{enumerate}[label=(\alph*)]
\item If $N$ is a positive power of $P$ or of $P^*$, then $\sum_i\mu_i\sum_jN_{ij}^2\le R$. The rows of $N$ are averages of rows of $P$ or $P^*$, so this follows from Jensen's inequality and stationarity.
\item For distinct times $i,j$ we have $\E M_{X_iX_j}\le R$ and $\E\langle M_{X_i,\cdot},M_{X_j,\cdot}\rangle\le R$. Given $X_i$, the law of $X_j$ is a row of a positive power of $P$ or $P^*$. The first bound follows from (a) and the Cauchy--Schwarz inequality. The second follows from Cauchy--Schwarz and stationarity. The first bound also holds with $P$ in place of $M$, by the same argument.
\item The walk cannot return to a state after one or two steps. For $\ell\ge3$ we have $\Prob(X_\ell=X_0)=\E P_{X_{\ell-1}X_0}\le R$ by (b).
\end{enumerate}

\emph{A random order.} Independently of the walk, mark each bank as an \emph{anchor} or a \emph{child} by a fair coin. Each child $i$ draws a parent from the distribution $M_{i,\cdot}$. If the parent is an anchor, the child is attached to it. Otherwise the child stays alone. This partitions the banks into groups. Permute the groups uniformly at random. Within a group, place the children in uniformly random order immediately \emph{before} their anchor if $M=P$, and immediately \emph{after} it if $M=P^*$.

\emph{Time one.} Consider the step $X_0\to X_1$. If $M=P$, then $X_0$ may be attached to $X_1$ and is then placed before it. If $M=P^*$, then $X_1$ may be attached to $X_0$ and is then placed after it. In both cases the step goes forward, and the probability of this attachment is $\frac14\sum_i\mu_i\sum_jM_{ij}^2=\frac R4$. The opposite attachment is impossible because the network is netted. In all other cases the relative order of $X_0$ and $X_1$ is fair, including the case of two children with a common anchor. A minus record at time $1$ means that the step goes backward. Its probability is therefore $\frac12\bigl(1-\frac R4\bigr)=\frac12-\frac R8$, compared with $\frac12$ for independent ranks.

\emph{Later times.} Let $k\ge2$. If $X_0,\dots,X_k$ are distinct and lie in distinct groups, their relative order is uniform, as it is for independent ranks. We bound the probability of the exceptional event. By (c), only the $\binom{k-1}2$ pairs of times at distance at least three can coincide, each with probability at most $R$. Two distinct banks share a group in two ways. One may be attached to the other, which has probability at most $\frac R4$ in each direction. Or both may be children of a common anchor, which has probability at most $\frac R8$ by (b). For each of the $k$ pairs of consecutive times only one direction of attachment is possible. All these bounds remain valid if we also require the two banks to be distinct. The exceptional event thus has probability at most
\begin{equation}\label{eq:exc}
  R\left[\binom{k-1}2+\frac58\binom{k+1}2-\frac k4\right].
\end{equation}

\emph{Range of the scores.} We claim that the contribution of time $k$ to $F^-$ takes values in an interval of length at most $t^{k-1}$. If $a\le b$, the interval is $[0,b^{k-1}]$. If $a>b$, the possible values are $0$ and $(-1)^jb^{k-1-j}(a-b)^j$ for $0\le j\le k-1$. A positive and a negative value have exponents $j$ of different parity. The sum of their magnitudes is at most the binomial expansion of $(b+(a-b))^{k-1}=a^{k-1}$.

\emph{Conclusion.} At each time $k\ge2$ the expected contribution exceeds its value for independent ranks by at most $t^{k-1}$ times \eqref{eq:exc}. From
\begin{gather*}
  \sum_{k\ge2}\binom{k-1}2t^{k-1}=\frac{t^2}{(1-t)^3},\qquad
  \sum_{k\ge2}\binom{k+1}2t^{k-1}=\frac1{(1-t)^3}-1,\\
  \sum_{k\ge2}k\,t^{k-1}=\frac1{(1-t)^2}-1
\end{gather*}
the total excess from times $k\ge2$ is at most $R\,V(t)$. Time one contributes $-\frac R8$. By \eqref{eq:cost}, the average of $B_\pi/W$ over the random order is at most the right-hand side of \eqref{eq:small}. Some order does at least as well as the average.
\end{proof}

If $V(t)\le\frac18$, then \eqref{eq:small} gives $B(L)/W\le D(a,b)$ for every netted network. With Proposition~\ref{prop:tour} this yields $\cnet(a,b)=D(a,b)$. The binomial series above shows that $V$ has nonnegative coefficients, so it is increasing on $[0,1)$. Moreover
\[
  V\bigl(\tfrac7{100}\bigr)=\frac{766129}{6434856}<\frac18 .
\]
This proves Theorem~\ref{thm:net}(ii). The equation $V(t)=\frac18$ has its root at $t\approx0.0728$. This threshold is sufficient, and we do not claim that it is necessary. If $V(t)<\frac18$, the supremum is not attained, because $R>0$ for every network.

\subsection{A strict improvement for all recovery rates}\label{sec:strict}
It remains to prove the upper bound in \eqref{eq:netbounds}. Choose $\pi$ uniformly at random, independently of the walk, and average \eqref{eq:pair} over $\pi$. Some $\pi$ satisfies $B_\pi+B_{\pi^{\rev}}\le$ the average, so $B(L)/W$ is at most half of the average of $(B_\pi+B_{\pi^{\rev}})/W$.

\emph{Case $a\le b$.} If $b=0$, then $\Delta=0$ and there is nothing to prove. Let $b>0$ and compare $C_2$ with $U_2=2$ in \eqref{eq:parts}. The banks $X_0,X_1,X_2$ are distinct, so their relative order is uniform.
\begin{itemize}
\item With probability $\frac13$, $X_2$ lies between $X_0$ and $X_1$. There is no record at time $2$, and $U_2-C_2=1$.
\item With probability $\frac13$, the three positions are monotone. The second record is of the same kind as the first, and $U_2-C_2=1-q$.
\item Otherwise the second record is of the other kind, and $U_2-C_2=0$.
\end{itemize}
Keeping only this deficit in \eqref{eq:parts} improves the average bound on $F^-+F^+$ by $(1-b)\,b\,(2-q)/3$. Multiplying by $(1-b)/2$ and using $b(2-q)=a+b$, we obtain an improvement of $(1-b)^2(a+b)/6=\Delta(a,b)$.

\emph{Case $a>b$.} We bound $\mathcal E$ in \eqref{eq:agg} from below, on average over $\pi$. We have $\sigma_0=\sigma_1$ with probability $\frac13$. The event $\sigma_0=\sigma_1=\sigma_2$ requires four distinct banks in monotone order, so its probability is at most $\frac2{24}=\frac1{12}$. Hence $\sigma_0=\sigma_1\ne\sigma_2$ with probability at least $\frac14$. On this event $F_2^{\sigma_1}=C_2\le b$, so $A_1=1-d\,C_2\ge1-bd$, while $C_1\le b$. Elsewhere $G_1\ge0$. So the average of $\mathcal E$ is at least $(1-b-bd)/4$. By \eqref{eq:agg} this improves the bound by $(b+d)(1-b-bd)/(4(1+bd))$, and $b+d=a$. Multiplying by $(1-b)/2$ gives $\Delta(a,b)$. It is positive, because $d\le1-b$ implies $1-b-bd\ge(1-b)^2>0$.

This completes the proof of Theorem~\ref{thm:net}. \qed

\subsection{Comparing the netting bounds}
Table~\ref{tab:net} compares the bounds. Near the origin netting lowers the constant only slightly. The largest reduction established here is at the corner $(0,1)$, where the exact constant falls from $\frac12$ to $\frac13$. Neither lower bound dominates the other. The upper bound $c-\Delta$ comes from averaging over a uniform order, and this method has a limit. For the directed $4$-cycle at $(a,b)=(1,0)$ the average over orders is exactly $\frac38=c-\Delta$, while the best order costs $\frac14$. A better bound there needs a different choice of orders.

\begin{table}[ht]
\caption{Bounds on the netted constant, to four decimals. The columns $D$ and ``triangle'' are lower bounds and $c-\Delta$ is an upper bound. In the rows marked ``$D$'' the exact value is $D(a,b)$, by Theorem~\ref{thm:net}(ii).}\label{tab:net}
\centering
\begin{tabular}{@{}ccccccc@{}}
\toprule
$a$ & $b$ & $c$ & $c-\Delta$ & $D$ & triangle & exact\\
\midrule
0 & 0 & 0.5000 & 0.5000 & 0.5000 & 0.3333 & $D$ \\
0.05 & 0.05 & 0.4988 & 0.4837 & 0.4831 & 0.3333 & $D$ \\
0.07 & 0.07 & 0.4976 & 0.4774 & 0.4762 & 0.3332 & $D$ \\
0 & 0.5 & 0.5000 & 0.4792 & 0.3863 & 0.3333 & open \\
0.5 & 0 & 0.5000 & 0.4375 & 0.4261 & 0.3333 & open \\
1 & 0 & 0.5000 & 0.3750 & 0.3679 & 0.3333 & open \\
0.5 & 0.5 & 0.3750 & 0.3333 & 0.3069 & 0.2917 & open \\
1 & 0.5 & 0.3000 & 0.2875 & 0.2500 & 0.2593 & open \\
0.5 & 0.9 & 0.1484 & 0.1461 & 0.1109 & 0.1336 & open \\
0 & 0.9 & 0.5000 & 0.4985 & 0.1732 & 0.3333 & open \\
\bottomrule
\end{tabular}
\end{table}

\section{Outside assets and outside creditors}\label{sec:open}

So far banks had no assets before the rescue and no creditors outside the network. We now drop both restrictions and keep only solvency. The order programs and the record formula survive almost unchanged. What changes is the comparison of the two scores, since the walk along payments can now leave the network.

\subsection{Solvent networks}\label{sec:openmodel}
Bank $i$ has outside assets $e_i\ge0$, owes $L_{ij}\ge0$ to bank $j$, with $L_{ii}=0$, and owes $d_i\ge0$ to outside creditors. Its total debt and its interbank claims are
\[
  \pb_i=\sum_jL_{ij}+d_i,\qquad \gamma_i=\sum_jL_{ji}.
\]
The network is \emph{solvent} if $\pb_i\le e_i+\gamma_i$ for all $i$, so that every bank can pay if all others do. We assume this throughout. Let $P_{ij}=L_{ij}/\pb_i$ and $Q=P\T$, with zero rows in $P$ where $\pb_i=0$. The recovery rate $a$ applies to all outside assets, whether held before or injected. For $p\in[0,\pb]$ the clearing operator is
\begin{equation}\label{eq:openPhi}
  \Phi_s(p)_i=
  \begin{cases}
    \pb_i & \text{if } e_i+s_i+(Qp)_i\ge \pb_i,\\
    a\,(e_i+s_i)+b\,(Qp)_i & \text{otherwise.}
  \end{cases}
\end{equation}
Again $\Phi_s$ is nondecreasing and $\Phi_s(\pb)=\pb$. An injection clears if $\pb$ is the only fixed point, and $B$ is the infimum of the cost of such injections. Once all debts are paid, bank $i$ holds at least $s_i$. So $B$ still measures a liquidity commitment that is recovered in the good outcome.

We compare $B$ with the \emph{total shortfall}
\[
  S=\sum_i(\pb_i-e_i)_+ ,
\]
the part of the debts that banks can only pay out of interbank claims. Solvency gives $(\pb_i-e_i)_+\le\gamma_i$, so $S\le W:=\sum_{i,j}L_{ij}$. If $S=0$, every bank is solvent on its own and $B=0$. For a balanced network without outside assets and creditors $S=W$, and we are back in the earlier setting. Let $\csol(a,b)$ be the supremum of $B/S$ over all solvent networks of all sizes with $S>0$. Bounds against $S$ are the stronger ones, and by Lemma~\ref{lem:reduce} below the supremum of $B/W$ is the same number.

\subsection{Reduction to zero surplus}
Call a network \emph{reduced} if $e_i+\gamma_i=\pb_i$ for all $i$.

\begin{lemma}\label{lem:reduce}
For every solvent network there is a reduced one with the same $\pb$ and the same $S$ such that every injection that clears the reduced network also clears the original one. In a reduced network $S=\sum_i\gamma_i=W$ and
\begin{equation}\label{eq:excessive}
  \pb P=\gamma\le\pb .
\end{equation}
\end{lemma}

\begin{proof}
Put $\gamma'_i=(\pb_i-e_i)_+\le\gamma_i$. Replace $e_i$ by $\min(e_i,\pb_i)$, multiply the claims $L_{ji}$ of bank $i$ by $\gamma'_i/\gamma_i$ if $\gamma_i>0$, and add what each debtor $j$ no longer owes inside the network to $d_j$. Then $\pb$ and $S$ are unchanged, the claims are $\gamma'$, and the network is reduced. At any $p\in[0,\pb]$ no bank receives more than before. A bank with $e_i>\pb_i$ is solvent under every $p$ before and after the change. So the new operator satisfies $\Phi'_s\le\Phi_s$ on $[0,\pb]$. If $p\ne\pb$ is a fixed point of $\Phi_s$, then $\Phi'_s(p)\le p$, and by Tarski's theorem $\Phi'_s$ has a fixed point in $[0,p]$. So if $s$ does not clear the original network, it does not clear the reduced one. The last claims follow from $\sum_i\pb_iP_{ij}=\sum_iL_{ij}=\gamma_j$ and $e_j\ge0$.
\end{proof}

Hence $\csol$ is the supremum over reduced networks. In these we discard banks with $\pb_i=0$, which have neither debts nor claims. By \eqref{eq:excessive} the measure $\pb$ is \emph{excessive} for $P$. In the balanced case it was stationary.

\subsection{The record formula with killing}
Let $b<1$, let the network be reduced, and fix an order $\pi=(1,\dots,n)$. Define $D_i$, $Q_i$, $T_i$, $H$ and $A=I+aH$ as in Section~\ref{sec:order}, now with $P_{ij}=L_{ij}/\pb_i$, and put
\begin{equation}\label{eq:k}
  k_i=(1-a)\,\pb_i-(b-a)\,\gamma_i=(1-a)\,e_i+(1-b)\,\gamma_i\ge0 .
\end{equation}
If the banks before $i$ pay in full and those in $D_i$ follow the default rule, their payment shortfall is $x^{(i)}=T_i\,(k-a\,s)_{D_i}$, and bank $i$ passes its test if and only if $s_i\ge(Q_ix^{(i)})_i$. The tests together read $As\ge Hk$. Let $s^*=A^{-1}Hk$ and let $B_\pi$ be the value of the order program $\min\{\one\T s:s\ge0,\ As\ge Hk\}$. Let $X_0,X_1,\dots$ be the walk with transition matrix $P$, which is \emph{killed} at state $i$ with probability $d_i/\pb_i$. The scores $F^\pm$ are defined as before from the records that occur while the walk is alive.

\begin{lemma}\label{lem:openorder}
Let $b<1$. In a reduced network $s^*\ge0$, $s^*$ clears, $B_\pi=\one\T s^*$, and $B=\min_\pi B_\pi$. Moreover
\begin{equation}\label{eq:opencost}
  B_\pi=\sum_ik_i\,\E_iF^-,\qquad
  B_\pi+B_{\pi^{\rev}}=\sum_ik_i\,\E_i\bigl[F^-+F^+\bigr].
\end{equation}
\end{lemma}

\begin{proof}
We list the changes to Sections~\ref{sec:order} and~\ref{sec:records}. In the proof of Lemma~\ref{lem:primal} the receipts $m(z)$ now lie in $[0,\gamma_i]$. For $s_i=0$ the function $z\mapsto a\,e_i+b\,m(z)-z$ is nonnegative at $0$, and at $z=\pb_i$ it is at most $e_i+\gamma_i-\pb_i=0$. At its zero the test excess $e_i+m(z_0)-\pb_i$ is at most $0$, so $s_i^*\ge0$. At $s_i=s_i^*$ the funds equal $\pb_i$, so the payment is at most $\max(a,b)\,\pb_i$, and the induction continues as before. In Lemma~\ref{lem:clears} the outside assets cancel in the subtraction. Lemma~\ref{lem:converse} uses only that a defaulting bank pays at most its funds.

The identity \eqref{eq:HK} rests on the strong Markov property, which holds for the killed walk, and the bounds of Lemma~\ref{lem:score} hold for finite paths as well. So $y=\one-af$ with $f_i=\E_iF^-$ is nonnegative and satisfies $A\T y=\one$ and $H\T y=f$. As in Proposition~\ref{prop:dual}, $s^*$ is optimal and $B_\pi=y\T Hk=f\T k$. Reversing the order exchanges $F^-$ and $F^+$.
\end{proof}

By \eqref{eq:k} each unit of outside assets enters the cost with weight $1-a$ and each unit of interbank claims with weight $1-b$. By \eqref{eq:excessive} the shortfall $S=\sum_i\pb_i\,\Prob_i(X_1\text{ alive})$ is the mass that makes the first step.

\subsection{Reverse pairs}
\begin{theorem}\label{thm:openpairs}
Let $b<1$. For every order of a reduced network,
\begin{equation}\label{eq:openpairs}
  B_\pi+B_{\pi^{\rev}}\le S\,\max\Bigl\{\frac{1-b^2}{1-b^2+ab},\ \frac{2-a-ab}2\Bigr\}.
\end{equation}
The first entry is at least as large as the second if and only if $a=0$ or $b(1+b)(b-a)\le1-b$. In particular this holds whenever $a\ge b$.
\end{theorem}

\begin{proof}
Put $\theta=b(b-a)$ and $\beta=a(1-b)$, so $1-\theta=1-b^2+ab>0$. The second statement follows from
\[
  \frac{2-a-ab}2-\frac{1-b^2}{1-\theta}=\frac{a\,[(1+b)\theta-(1-b)]}{2(1-\theta)} .
\]

\emph{Case $a\ge b$.} We follow Section~\ref{sec:pairs} and use its notation, with $d=a-b$. A score is zero if no further step is made. Write $\langle Z\rangle=\sum_i\pb_i\E_iZ$, and let
\[
  U=\langle F_1^{\sigma_0}\rangle,\qquad V=\langle F_1^{-\sigma_0}\rangle,\qquad
  G=\langle\ind{\sigma_0=\sigma_1}(A_1-C_1)\rangle\ge0,
\]
where only paths alive at time $1$ count. Lemma~\ref{lem:edge} holds on these paths and gives $\langle A_0\rangle=S-dU$ and $\langle C_0\rangle\le bV$. The walk restarted at time $1$ has initial measure $\pb P\le\pb$, and scores are nonnegative. Hence
\[
  \langle A_1\rangle\le\langle A_0\rangle,\qquad \langle C_1\rangle\le\langle C_0\rangle .
\]
This replaces stationarity. Since $U=\langle C_1\rangle+G$ and $V=\langle A_1\rangle-G$, we get
\[
  V+dU\le S-G,\qquad U-bV\le G .
\]
Multiply these by $1-b+bd\ge0$ and $bd\ge0$ and add. The result is
\[
  (1+bd)\bigl[dU+(1-b)V\bigr]\le(1-b+bd)\,S-(1-b)\,G\le(1-b+bd)\,S .
\]
By \eqref{eq:k}, \eqref{eq:opencost} and $\sum_i\gamma_i\E_i[F^-+F^+]=U+V$,
\[
  B_\pi+B_{\pi^{\rev}}=(1-a)\langle A_0+C_0\rangle+d(U+V)\le(1-a)S+a\bigl[dU+(1-b)V\bigr],
\]
and the last two displays give the bound $S\bigl(1-\frac{ab}{1+bd}\bigr)=S\,\frac{1-b^2}{1-b^2+ab}$.

\emph{Case $a\le b$.} The argument of Section~\ref{sec:pairs} applies to a path with exactly $N$ steps. Summation by parts now has the nonnegative weights $(1-b)b^{k-1}$ for $k<N$ and $b^{N-1}$ for $k=N$. So $F^-+F^+$ is at most the sum of the first $N$ terms of
\[
  1,\ b,\ \theta,\ \theta b,\ \theta^2,\ \theta^2b,\dots
\]
Let $S_n=\sum_i\pb_i\Prob_i(X_n\text{ alive})$. Then $S_1=S$, and $\sum_i\gamma_i\Prob_i(X_n\text{ alive})=S_{n+1}$ by \eqref{eq:excessive}. Since $k_i\ge0$, and since $b(1-a)-(b-a)=\beta$, taking expectations gives
\begin{equation}\label{eq:Sn}
  B_\pi+B_{\pi^{\rev}}\le\sum_{m\ge0}\theta^m\bigl[(1-a)S_{2m+1}+\beta S_{2m+2}-\theta S_{2m+3}\bigr].
\end{equation}
The differences $S_n-S_{n+1}=\sum_i(\pb_i-\gamma_i)\Prob_i(X_n\text{ alive})$ are nonnegative and nonincreasing. So the sequence $S_n$ is nonincreasing and convex.

Let $M$ be the maximum in \eqref{eq:openpairs}, and write $x=S_{2m+1}$ and $x'=S_{2m+3}$. By convexity $S_{2m+2}\le(x+x')/2$. Since $\frac{2-a-ab}2=1-a+\frac\beta2$, the bracket in \eqref{eq:Sn} is at most $M(x-\theta x')$. Indeed the difference is at least
\[
  \Bigl(M-1+a-\frac\beta2\Bigr)x+\Bigl(\theta-M\theta-\frac\beta2\Bigr)x'
  \ \ge\ \bigl[M(1-\theta)-(1-b^2)\bigr]x'\ \ge\ 0,
\]
where we used $x\ge x'\ge0$ and $1-a+\beta-\theta=1-b^2$. The sum over $m$ telescopes, and its value is at most $MS_1=MS$.
\end{proof}

\subsection{Two banks}
Recall $\lambda=bq$ and $\nu=1-b-q$ from \eqref{eq:cstar}. The condition $\lambda\le\nu$ is equivalent to $b(1+b)(b-a)\le1-b$. It holds for $a\ge b$. In Phase II both $\lambda$ and $\nu$ are positive.

\begin{theorem}\label{thm:two}
Over solvent networks with two banks and $S>0$, the supremum of $B/S$ is $c^*(a,b)$.
\end{theorem}

\begin{proof}
Here $b<1$. The edge $b=1$ is treated in Section~\ref{sec:openedge}. In Phase I the upper bound is Theorem~\ref{thm:openpairs}, and the reciprocal pair attains it. So let $a<b$. By Lemma~\ref{lem:reduce} we may take a reduced network. If a debt $L_{12}$ or $L_{21}$ is zero, then rescuing banks in the right order costs nothing. Let both be positive, put $\theta=b(b-a)$ and $\beta=a(1-b)$ as before, and let
\[
  x=L_{12},\qquad y=L_{21},\qquad u=\gamma_1/\pb_1=y/\pb_1,\qquad v=\gamma_2/\pb_2=x/\pb_2.
\]
Lemma~\ref{lem:openorder} gives the cost $y\,\ell(u,v)$ for the order $(1,2)$ and $x\,\ell(v,u)$ for $(2,1)$, where
\[
  \ell(u,v)=\frac{1-a+\beta v-\theta uv}{1-\theta uv}>0 .
\]
As $B$ is the smaller cost and $S=x+y$,
\begin{equation}\label{eq:harm}
  \frac BS\le\Bigl(\frac1{\ell(u,v)}+\frac1{\ell(v,u)}\Bigr)^{-1},
\end{equation}
with equality if the two costs agree.

\emph{One bank has no outside assets.} Fix $p=uv$ and let $K=1-a-\theta p$. Then $\beta\le K$, because $1-a-\theta-\beta=(1-b)(1+b-2a)\ge0$. For $c>0$ and $c'=c(1-\theta p)$ the right-hand side of \eqref{eq:harm} is at most $c$ if and only if
\[
  (K+\beta u)(K+\beta v)\le c'\bigl(2K+\beta(u+v)\bigr).
\]
The left-hand side equals $K(2K+\beta(u+v))-K^2+\beta^2p$, and $\beta^2p\le K^2$. So the inequality holds if $K\le c'$. If $K>c'$, the difference of the two sides increases with $u+v$. Now $u+v\le1+p$ since $(1-u)(1-v)\ge0$, and equality holds at $(u,v)=(1,p)$. It is therefore enough to bound \eqref{eq:harm} for $u=1$.

\emph{One variable.} Let $A_1(v)=1-ab-\theta v$ and $A_2(v)=1-a+(\beta-\theta)v$. Then $\ell(v,1)=A_1/(1-\theta v)$ and $\ell(1,v)=A_2/(1-\theta v)$, and one checks that
\begin{equation}\label{eq:twoid}
  (1-b)^2(1+b)\,(1-\theta v)=\lambda A_2(v)+\nu A_1(v).
\end{equation}
With $\varrho=A_2/A_1$, the inverse of the right-hand side of \eqref{eq:harm} is
\begin{equation}\label{eq:rho}
  (1-\theta v)\Bigl(\frac1{A_1}+\frac1{A_2}\Bigr)
  =\frac{(1+\varrho)(\lambda+\nu/\varrho)}{(1-b)^2(1+b)}
  =\frac{\lambda+\nu+\lambda\varrho+\nu/\varrho}{(1-b)^2(1+b)} .
\end{equation}
As $v$ runs from $0$ to $1$, $\varrho$ increases from $\frac{1-a}{1-ab}$ to $1$ (it is constant if $a=0$). The minimum of $\lambda\varrho+\nu/\varrho$ over this interval is attained at $\varrho=1$ in Phase I, at $\varrho=\sqrt{\nu/\lambda}$ in Phase II, and at the left end $v=0$ in Phase III. By \eqref{eq:rho} the corresponding values of \eqref{eq:harm} are the three entries of \eqref{eq:cstar}. This proves the upper bound.

\emph{Realization.} Let $0<v\le1$ and take
\[
  x=A_2(v),\quad y=A_1(v),\quad (e_1,d_1)=(0,\,y-x),\quad (e_2,d_2)=\Bigl(\frac xv-x,\ \frac xv-y\Bigr).
\]
These data are nonnegative, because $A_1-A_2=\beta(1-v)$ and $A_2-vA_1=(1-v)(1-a-\theta v)\ge0$. The network is reduced with $\pb=(y,x/v)$ and $u=1$, and both orders cost $A_1A_2/(1-\theta v)$. So \eqref{eq:harm} is an equality. This construction does not use $a<b$. If $a\ge b$, then $\theta\le0$ and the same signs hold. In Phases I and II we choose the optimal $v>0$. In Phase III we let $v\to0$.
\end{proof}

In Phase III the second bank has a very large outside book. If it defaults, it loses close to the fraction $1-a$ of everything it owns, however well the first bank pays. A high interbank recovery rate cannot help, since interbank claims are a negligible part of its assets.

\subsection{Full interbank recovery and zero outside recovery}\label{sec:openedge}
The operator \eqref{eq:openPhi} is nondecreasing in $a$ and $b$, because the solvency test does not involve them. As in the proof of Lemma~\ref{lem:reduce}, Tarski's theorem shows that raising $a$ or $b$ cannot raise $B$. So $\csol$ and $c^*$ are nonincreasing in $a$ and in $b$.

\begin{proposition}\label{prop:openedge}
We have $\csol(a,1)=\frac{1-a}2$ for all $a$, and $\csol(0,b)=\frac12$ for all $b$. Both values are already the suprema over two banks.
\end{proposition}

\begin{proof}
For $b'<1$, Lemma~\ref{lem:reduce} and Theorem~\ref{thm:openpairs} bound $B/S$ at $(a,1)$ by half of the maximum in \eqref{eq:openpairs} at $(a,b')$. As $b'\uparrow1$ this tends to $\frac{1-a}2$. For the lower bound let $0<v<1$ and
\[
  L_{12}=L_{21}=1,\qquad e=d=\bigl(0,\tfrac1v-1\bigr),\qquad S=2 .
\]
Suppose that $s_1+s_2<\frac{(1-a)(1-v)}{1-v+av}$. Let both banks follow the default rule. Then
\[
  p_1=a+\frac{a(s_1+vs_2)}{1-v},\qquad p_2=a\bigl(\tfrac1v-1+s_2\bigr)+p_1,
\]
and the funds fall short of the debts by $1-p_1-(1-a)s_1>0$ and $1-p_1-s_2>0$. So $p$ is a fixed point other than $\pb$. Hence $B/S\ge\frac{(1-a)(1-v)}{2(1-v+av)}$, which tends to $\frac{1-a}2$ as $v\to0$.

At $a=0$ and $b<1$ both entries in \eqref{eq:openpairs} equal $1$, and the reciprocal pair has $B/S=\frac12$. The point $(0,1)$ is covered by the first claim.
\end{proof}

For balanced networks the constant drops to $0$ on the edge $b=1$ if $a>0$. Outside assets remove this discontinuity: for each fixed $a$ we have $c^*(a,b)\to c^*(a,1)$ as $b\to1$.

\subsection{A single rescue order distribution for all three phases}\label{sec:clock}
An arbitrary order and its reverse can both cost more than $c^*S$. For example, take two disjoint copies of the pair in Proposition~\ref{prop:openedge} and put their banks in opposite relative orders. As $v\downarrow0$, each order costs $(2-a-ab)S/4$ in the limit. Instead we give priority, in probability, to banks that depend more heavily on their debtors.

Throughout the clock argument let $0\le a\le b<1$. Use Lemma~\ref{lem:reduce} first and discard zero debts. Only now set
\[
 r_i=\sum_j L_{ji}=\pb_i-e_i,\qquad z_i=r_i/\pb_i\in[0,1].
\]
Before reduction, claims can exceed total debt. The clock rate below always uses the reduced ratio. Write
\[
 A=1-a,\quad D=1-b,\quad \delta=b-a,\quad \beta=aD,\quad
 B_0=1-ab,\quad q=b\delta,\quad V=B_0-q=1-b^2 .
\]
We have $B_0=A+\beta$. The symbols $A$ and $Q$ now denote scalars. We write the earlier order matrix as $I+aH$ and the receipt matrix as $P\T$. Let $G(z)=A-\delta z\ge D>0$, so $k_i=\pb_iG(z_i)$. For $0\le t\le q$ and $0\le v\le1$ define
\begin{equation}\label{eq:curve}
 N_t(v)=A+(\beta-t)v,\quad E_t(v)=B_0-tv,\quad
 C_t(v)=\frac{N_t(v)E_t(v)}{(1-tv)(N_t(v)+E_t(v))}.
\end{equation}
The two affine factors are positive at both endpoints. By \eqref{eq:rho} and the realization in Theorem~\ref{thm:two},
\[
 C:=c^*(a,b)=\max_{0\le v\le1}C_q(v)\ge C_q(0)=\frac{AB_0}{A+B_0}=:C_{\rm III}.
\]
Indeed $N_q=A_2$ and $E_q=A_1$. For $a=b$ the maximum is at $1$, and for $a=0$ the curve is constant.

\begin{theorem}[Expected liquidity at each bank]\label{thm:clock}
In a reduced network, draw one independent exponential clock $T_i$ per bank. Use increasing clock times for the rescue order, with rates
\begin{equation}\label{eq:rate}
 Q=\min(q,D),\qquad \theta(z_i)=\frac{N_Q(z_i)}{E_Q(z_i)} .
\end{equation}
Then $\E_T[s_i^*]\le C r_i$ for each $i$. Only the rates use $Q$. The payment equations retain the original recoveries.
\end{theorem}

For an order $\pi$ of the remaining banks, the probability of that order is the Plackett--Luce weight $\prod_{j=1}^n \theta(z_{\pi_j})/\bigl(\sum_{k=j}^n\theta(z_{\pi_k})\bigr)$ by the exponential race at each step.

The rate increases weakly from $m:=A/B_0$ to $1$. Indeed
\[
 \theta'(z)=\frac{\beta(B_0-Q)}{E_Q(z)^2},\qquad
 1-\theta(z)=\frac{\beta(1-z)}{E_Q(z)} .
\]
As $E_Q(z)\ge V=D(1+b)$ and $A(1+b)-B_0=\delta$, we have
\begin{equation}\label{eq:rateslack}
 \frac1{1+b}\le m\le\theta(z)\le1,\qquad
 1-\theta(z)\le\frac{a(1-z)}{1+b}.
\end{equation}
If $b=0$ then $a=0$. The clocks give a uniform order, so each incoming debt contributes half its value in expectation by the first test formula of Remark~\ref{rem:zero}. Henceforth take $b>0$ and put $\rho=\delta/b\in[0,1]$, with $0^0=1$.

\subsubsection{Following a missing payment backward}
Fix the clocks. Different banks have distinct times almost surely. Every visit to the same bank uses exactly the same time. Write $\sigma$ for the first positive weak minus record, setting $\sigma=\infty$ if killing occurs first. Let $J$ have entries $J_{ji}=\E_j[b^{\sigma-1}\ind{\sigma<\infty,\,X_\sigma=i}]$, with zero contribution when $\sigma=\infty$. Its row sums are at most one. The argument of \eqref{eq:HK} gives
\[
 H\T=J(I-bJ)^{-1},\qquad
 (s^*)\T=k\T H\T(I+aH\T)^{-1}=k\T J(I-\delta J)^{-1}.
\]
In particular the column for bank $i$ counts precisely walks ending there at a weak minimum. A walk of $h$ steps with $j$ intermediate weak records splits into $j+1$ record segments. Its discount is $b^{h-1-j}\delta^j=b^{h-1}\rho^j$. The initial visit is excluded and every subsequent tie at the running minimum counts.

If $r_i=0$ no positive-length walk ends at $i$ and $s_i^*=0$. Otherwise start a backward walk at $y_0=i$, independently of the clocks. At a bank $v$ with $r_v>0$ choose its debtor $u$ with probability $R_{vu}=L_{uv}/r_v$. On reaching a zero row, include the term for arrival and then stop. For every positive-probability prefix,
\begin{equation}\label{eq:reversewalk}
 \pb_{y_h}\prod_{j=1}^h P_{y_j y_{j-1}}
 = r_i\left(\prod_{j=1}^h R_{y_{j-1}y_j}\right)
       \prod_{j=1}^{h-1}z_{y_j}.
\end{equation}
This follows by cancelling each occurrence separately, even on cycles. No division by $r_{y_h}$ is needed, and $G(0)=A$.

On a fixed backward word write $v_j=z_{y_j}$ and $\xi_j=T_{y_j}$. To score a forward walk starting at clock time $t$ and continuing through $\xi_\ell,\ldots,\xi_0$, define
\[
 M_\ell(t)=
 \left(\prod_{j=1}^\ell bv_j\right)
 \ind{\xi_0\le\min(t,\xi_1,\ldots,\xi_\ell)}
 \rho^{\sum_{j=1}^\ell\ind{\xi_j\le\min(t,\xi_{j+1},\ldots,\xi_\ell)}} .
\]
An empty clock list leaves $t$ alone in the minimum. If $t<\xi_\ell$ the running minimum stays at $t$. Otherwise $\xi_\ell$ is a weak record, including at equality. Thus
\begin{equation}\label{eq:multiplier}
 M_0(t)=\ind{t\ge\xi_0},\qquad
 M_\ell(t)=v_\ell
 \begin{cases}
 b M_{\ell-1}(t)&t<\xi_\ell,\\
 \delta M_{\ell-1}(\xi_\ell)&t\ge\xi_\ell .
 \end{cases}
\end{equation}
For instance, on $i,j,i,j,i$ with $T_i<T_j$ and both ratios one, the fourth term is $G(1)b^2\delta$. The middle visit to $i$ ties the starting clock.

By \eqref{eq:reversewalk} the first $N$ steps contribute $r_i\E_i^R F_N$ to the expected injection, where
\begin{equation}\label{eq:word}
 F_N=\E_T\sum_{h=1}^N G(v_h)M_{h-1}(\xi_h)
\end{equation}
uses only the available steps if the walk stops earlier. The cutoff counts steps, not records. Each summand lies between zero and $Ab^{h-1}$, so $\E_T[s_i^*]=r_i\lim_{N\to\infty}\E_i^R F_N$. Closed classes need no special treatment.

\subsubsection{Induction up to the first return}
Fix the endpoint $i$. We prove by strong induction that for every integer $N\ge0$ and every deterministic word $y_0,\ldots,y_N$ with $y_0=i$ and $y_{j+1}\ne y_j$, we have $F_N\le C$. For $N=0$ the sum is empty. Suppose $N\ge1$ and the claim holds at every smaller length. Write $w=v_0$, $\iota=\theta(w)$ and let $\tau$ be the first positive return to $i$, or infinity in its absence.

For $1\le\ell\le N$ with $\ell<\tau$, put
\[
 \begin{aligned}
 V_\ell&=\{y_1,\ldots,y_\ell\},&
 m_\ell&=\min_{1\le j\le\ell}\xi_j,&
 S_\ell&=\{\xi_0<m_\ell\},\\
 \Theta_\ell&=\iota+\sum_{v\in V_\ell}\theta(z_v),&
 P_\ell&=\Prob(S_\ell)=\iota/\Theta_\ell,&
 \mu_\ell&=\prod_{j=1}^\ell bv_j .
 \end{aligned}
\]
The rate sum counts distinct banks and the product counts all visits. The multiplier vanishes off $S_\ell$ or for $t<\xi_0$. On $S_\ell$ it satisfies
\[
 M_\ell(t)=\mu_\ell\quad(\xi_0\le t<m_\ell),\qquad
 0\le M_\ell(t)\le\rho\mu_\ell\quad(t\ge m_\ell).
\]
Below $m_\ell$ no intermediate record occurs. At or above it, at least one occurrence of the minimum is a record. This includes revisits exactly at $m_\ell$.

Define
\[
 \kappa(h)=G(w)+\delta w C h/\iota,\qquad
 \Psi(h)=\max\{\rho,\kappa(h)\}.
\]
We prove by backward induction in $\ell$ the unconditional bound
\begin{equation}\label{eq:tail}
 \E_T\sum_{h=\ell+1}^N G(v_h)M_{h-1}(\xi_h)
 \le P_\ell\mu_\ell\Psi(\Theta_\ell).
\end{equation}
At $\ell=N$ the tail is empty if there has been no return. Otherwise the following return step starts the backward induction at $\ell=\tau-1$.

\emph{Return to the endpoint.}
If $y_{\ell+1}=i$, then $M_\ell(\xi_0)=\mu_\ell\one_{S_\ell}$ and
\[
 M_{\ell+1}=\one_{S_\ell}\delta w\mu_\ell M_0 .
\]
All later updates in \eqref{eq:multiplier} are linear. Thus the later sum equals the suffix sum starting at this return, multiplied by $\one_{S_\ell}\delta w\mu_\ell$. Drop the indicator pointwise before taking expectation, since the suffix sum is nonnegative. The unconditional suffix has the original clock law, even if all its banks have appeared before. It starts at $i$ and has length $N-\ell-1<N$, so the outer induction bounds its expectation by $C$. Including the return term gives
\[
 P_\ell\mu_\ell G(w)+\delta w\mu_\ell C=P_\ell\mu_\ell\kappa(\Theta_\ell).
\]

\emph{Repeat of another bank.}
Put $z=v_{\ell+1}$. If $y_{\ell+1}$ has been seen, its clock is at least $m_\ell$. The distinct set stays fixed. In fact, for $h=\ell+1$ the previous occurrence lies at some $1\le j\le h-2$. The bank at $h-1$ differs from both $i$ and $y_h$, so $h\ge3$ and $\Theta_\ell-\iota\ge2m$. The maximum in $\Psi$ lets us use an even simpler estimate. By the upper level and the next tail bound, it suffices that
\[
 (1-bz)\Psi(\Theta_\ell)-\rho G(z)
 \ge\rho[1-bz-G(z)]=\rho a(1-z)\ge0.
\]

\emph{First visit to another bank.}
Write $\Theta=\Theta_\ell=\iota+W$, $z=v_{\ell+1}$ and $t=\theta(z)$. We have $W\ge m$. The next term vanishes off $S_{\ell+1}$, of probability $\iota/(\Theta+t)$. Given that the endpoint rings first, the new bank rings second with probability $p=t/(W+t)$ by exponential memorylessness. Only then can its clock be below $m_\ell$. Apply the two levels and add the unconditional tail estimate at $\ell+1$. Since $P_\ell=(1+t/\Theta)P_{\ell+1}$, it suffices, even for $\mu_\ell=0$, to prove
\begin{equation}\label{eq:fresh}
 G(z)[\rho+(1-\rho)p]+bz\Psi(\Theta+t)
 \le (1+t/\Theta)\Psi(\Theta).
\end{equation}
Indeed $(1+t/\Theta)\kappa(\Theta)=\kappa(\Theta+t)+G(w)t/\Theta$. Also $\Psi(\Theta)\ge G(w)$ and $\Psi(\Theta)\ge\rho$. Taking the maximum gives
\[
 (1+t/\Theta)\Psi(\Theta)\ge\Psi(\Theta+t)+G(w)t/\Theta .
\]
Now $G(w)\ge D>0$ and $\iota\le1$. Set $M=\max(D,\rho)\le\Psi(\Theta+t)$ and $y=1-z$. The right side of \eqref{eq:fresh} minus its left side is at least
\[
 \Delta(M)=(D+by)M+\frac{Dt}{W+1}-(D+\delta y)\frac{t+\rho W}{W+t}.
\]
A single regrouping gives
\begin{align*}
 (W+t)\Delta(M)
 &=D\left[(M-\rho)W+Mt-\frac{t(1-t)}{W+1}\right]\\
 &\quad+by\left[(M-\rho)t+(M-\rho^2)W\right]\\
 &\ge D\left[aWy-\frac{t(1-t)}{W+1}\right]\ge0 .
\end{align*}
Here $M-\rho^2=M(1-\rho)+\rho(M-\rho)\ge Da/b$. Finally \eqref{eq:rateslack} gives $t(1-t)\le ay/(1+b)$ and $W(W+1)\ge W\ge1/(1+b)$. This proves \eqref{eq:tail}.

\emph{First step.}
Let $u=v_1$ and $\pi_0=\theta(w)/(\theta(w)+\theta(u))$. The first term has expectation $\pi_0G(u)$. Adding \eqref{eq:tail} at $\ell=1$ and using $bA-\delta=\beta$ gives
\[
 F_N\le\pi_0[G(u)+bu\Psi(\iota+\theta(u))]
 =\max\{\pi_0[A+\beta u-qwu]+qwuC,\ \pi_0 A\}.
\]
The second entry is at most $A/(1+m)=C_{\rm III}\le C$. To close the induction it remains to show
\begin{equation}\label{eq:firststep}
 \pi_0[A+\beta u-qp]\le(1-qp)C,\qquad p=uw .
\end{equation}

\subsubsection{Comparison at a fixed product}
We first prove the comparison with the rate parameter $Q$ on both sides,
\begin{equation}\label{eq:fixedproduct}
 \pi_0[A+\beta u-Qp]\le(1-Qp)C_Q(p).
\end{equation}
Normalize by $A>0$, writing $x=\beta/A$, $y=Q/A$ and $s=D/A$. Then
\[
 x=as,\quad y=\min\{s,b(1-s)\}\le\min\{s,1-s\}\le\tfrac12,\quad
 x+y\le as+b(1-s)\le1 .
\]
Put $K_v=N_Q(v)/A=1+(x-y)v$ and $L_v=E_Q(v)/A=1+x-yv$ locally. Since $\pi_0=L_uK_w/(L_uK_w+K_uL_w)$, clearing positive denominators in \eqref{eq:fixedproduct} leaves the sign of
\[
 Z_*=L_pK_p(L_uK_w+K_uL_w)-(1+xu-yp)(L_p+K_p)L_uK_w .
\]
Expanding with $p=uw$ gives $Z_*=x(1-u)(1-w)Z$, where
\begin{align*}
 Z={}&1+x-uy(x+2)+uw(-x^3+x^2y-x^2+y^2-y)\\
    &+u^2w(2y^2-xy)+u^2w^2y^2(x-y).
\end{align*}
No factor that could vanish has been divided out.

Set $x=X(1-Y/2)$ and $y=Y/2$. This covers the domain above because $Y=2y$ and $X=x/(1-y)$ lie in $[0,1]$. The polynomial $16Z$ in $\mathbf v=(u,w,X,Y)$ has degree vector $\mathbf d=(2,2,3,3)$. If $c_{\mathbf k}$ are its power coefficients, the coefficients in the product Bernstein basis
$\prod_j\binom{d_j}{i_j}v_j^{i_j}(1-v_j)^{d_j-i_j}$, multiplied by $\prod_j d_j!=144$, are
\begin{equation}\label{eq:bern}
 b_{\mathbf i}=\sum_{\mathbf k\le\mathbf i}c_{\mathbf k}
 \prod_{j=1}^4 (d_j-k_j)!\,\frac{i_j!}{(i_j-k_j)!}.
\end{equation}
This follows by multiplying each $v_j^{k_j}$ by $(v_j+(1-v_j))^{d_j-k_j}$ and expanding. Table~\ref{tab:bern} gives all entries. Every basis function is nonnegative on the closed cube, so $Z\ge0$, proving \eqref{eq:fixedproduct}.

\begin{table}[ht]
\caption{Scaled Bernstein coefficients of $16Z(u,w,X(1-Y/2),Y/2)$. Rows give $(i_u,i_w)$. Within each $i_X$ block the columns run from $i_Y=0$ to $3$. The minimum is $0$, the maximum $4608$ and the sum $327336$. Five entries vanish.}\label{tab:bern}
\centering\scriptsize
\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}c*{4}{@{\hspace{7pt}}r r r r}@{}}
\toprule
$(i_u,i_w)$ & \multicolumn{4}{c}{$i_X=0$} & \multicolumn{4}{c}{$i_X=1$} & \multicolumn{4}{c}{$i_X=2$} & \multicolumn{4}{c}{$i_X=3$}\\
\midrule
00 & 2304 & 2304 & 2304 & 2304 & 3072 & 2944 & 2816 & 2688 & 3840 & 3584 & 3328 & 3072 & 4608 & 4224 & 3840 & 3456 \\
01 & 2304 & 2304 & 2304 & 2304 & 3072 & 2944 & 2816 & 2688 & 3840 & 3584 & 3328 & 3072 & 4608 & 4224 & 3840 & 3456 \\
02 & 2304 & 2304 & 2304 & 2304 & 3072 & 2944 & 2816 & 2688 & 3840 & 3584 & 3328 & 3072 & 4608 & 4224 & 3840 & 3456 \\
10 & 2304 & 1920 & 1536 & 1152 & 3072 & 2496 & 1952 & 1440 & 3840 & 3072 & 2368 & 1728 & 4608 & 3648 & 2784 & 2016 \\
11 & 2304 & 1824 & 1392 & 1008 & 3072 & 2400 & 1808 & 1296 & 3648 & 2880 & 2176 & 1560 & 3456 & 2976 & 2352 & 1728 \\
12 & 2304 & 1728 & 1248 & 864 & 3072 & 2304 & 1664 & 1152 & 3456 & 2688 & 1984 & 1392 & 2304 & 2304 & 1920 & 1440 \\
20 & 2304 & 1536 & 768 & 0 & 3072 & 2048 & 1088 & 192 & 3840 & 2560 & 1408 & 384 & 4608 & 3072 & 1728 & 576 \\
21 & 2304 & 1344 & 672 & 288 & 3072 & 1792 & 896 & 384 & 3456 & 2048 & 1024 & 432 & 2304 & 1536 & 768 & 288 \\
22 & 2304 & 1152 & 576 & 288 & 3072 & 1536 & 768 & 384 & 3072 & 1536 & 768 & 384 & 0 & 0 & 0 & 0 \\
\bottomrule
\end{tabular}
\end{table}

\subsubsection{Returning to the payment parameter}
Let $d=q-Q\ge0$, so $d(D-Q)=0$. From \eqref{eq:curve},
\[
 \frac{\dd}{\dd p}\frac1{C_t(p)}
 =\frac{abt}{E_t(p)^2}+\frac{a(t-D)}{N_t(p)^2}.
\]
When $d>0$ both $t=Q=D$ and $t=q$ give nonnegative derivatives, so both curves are maximized at zero. Thus $C_Q(p)\le C$ and $dC=dC_{\rm III}$, also true when $d=0$. By \eqref{eq:rateslack}, $\pi_0\ge m/(1+m)\ge C_{\rm III}$ since $B_0\le1$. Consequently
\begin{align*}
 \pi_0[A+\beta u-qp]
 &=\pi_0[A+\beta u-Qp]-\pi_0dp\\
 &\le(1-Qp)C_Q(p)-dpC_{\rm III}\\
 &\le(1-qp)C .
\end{align*}
This proves \eqref{eq:firststep}, completes the induction and, by \eqref{eq:word}, proves Theorem~\ref{thm:clock}. \qed

\begin{corollary}[All solvent networks]\label{cor:square}
For every $n\ge2$, every solvent network with $L_{ii}=0$ and $S>0$, and every $(a,b)\in[0,1]^2$, we have $B\le c^*(a,b)S$. The constant is sharp for each such $n$.
\end{corollary}
\begin{proof}
Lemma~\ref{lem:reduce} preserves $S$ and carries clearing injections back to the original network. For $a\le b<1$, sum Theorem~\ref{thm:clock} and use Lemma~\ref{lem:openorder} to select an order costing at most the mean. For $a>b$ use Theorem~\ref{thm:openpairs} and take the cheaper order. Proposition~\ref{prop:openedge} covers $b=1$. Theorem~\ref{thm:two} gives sharpness, since adjoining isolated zero-debt banks changes neither $B$ nor $S$. Finally, for $a>0$ and $b<1$ outside Phase I, \eqref{eq:rho} gives a strict improvement over the balanced pair's ratio at $v=1$. This proves all parts of Theorem~\ref{thm:open}.
\end{proof}

\begin{example}[Why clip the rate?]\label{ex:clip}
Let $(a,b)=(2/5,9/10)$. Each bank owes the other one unit. Take $\pb=(1000,1250/1081)$ and $e_i=d_i=\pb_i-1$. Both claims are one and the ratios are $w=1/1000$ and $u=1081/1250$. Here $q=9/20$, $Q=1/10$ and $C=48/155$. Bank~1 needs cash only when it rings first. By the two-bank order formula its expectation at rate parameter $t$ is
\[
 \frac{N_t(w)E_t(u)}{N_t(w)E_t(u)+N_t(u)E_t(w)}
 \frac{A+\beta u-quw}{1-quw}.
\]
Substitution gives
\[
 \underbrace{\frac{121878073472639}{394994174223778}}_{t=Q}
 <\frac{48}{155}<
 \underbrace{\frac{5961552501300119}{19202973511492038}}_{t=q}.
\]
Thus the unclipped rule fails for a bank with a positive claim. A bank with zero claims would receive zero under either rule.
\end{example}

\begin{table}[ht]
\caption{Sharp fractions to four decimals. The balanced column uses total debt. The solvent column uses total shortfall and applies at every size $n\ge2$.}\label{tab:open}
\centering
\begin{tabular}{@{}ccccc@{}}
\toprule
$a$ & $b$ & phase & balanced $c$ & solvent $c^*$\\
\midrule
0.8 & 0.4 & I & 0.3621 & 0.3621 \\
0.5 & 0.7 & I & 0.2965 & 0.2965 \\
0.5 & 0.73 & II & 0.2807 & 0.2813 \\
0.7 & 0.83 & II & 0.1744 & 0.1758 \\
0.5 & 0.77 & III & 0.2570 & 0.2758 \\
0.6 & 0.85 & III & 0.1762 & 0.2202 \\
0.4 & 0.9 & III & 0.1727 & 0.3097 \\
0.1 & 0.9 & III & 0.3393 & 0.4525 \\
0.4 & 1 & edge & 0.0000 & 0.3000 \\
\bottomrule
\end{tabular}
\end{table}

\subsection{What remains open}\label{sec:openrest}
Table~\ref{tab:open} illustrates the effect of outside positions. Example~\ref{ex:clip} leaves a distinct question in Phase III when $q>1-b$. Do the unclipped rates still give $\E_T[\sum_i s_i^*]\le c^*S$ on every reduced network? An excess at one bank might be offset elsewhere.

For balanced networks with bilateral netting, the bounds in Theorem~\ref{thm:net} leave the exact constant undetermined for $b<1$ outside the small-recovery region proved here. Two other questions concern the model itself. How does the guarantee change if asset sales depress prices, or if the rescuer observes only part of the liability matrix?

\section{Formal verification and numerical checks}\label{sec:verify}

\subsection{Theorem-to-Lean correspondence}
The companion development uses Lean~4 \cite{Lean} with Mathlib \cite{Mathlib}, both at version 4.37.0.
The structure \lean{Network} encodes the hypotheses of Theorem~\ref{thm:main}. The operator \eqref{eq:Phi} is \lean{Network.Phi}, and $B(L)$ is \lean{Network.bailoutCost}, defined as an infimum over injections for which $w$ is the only fixed point. The theorem \lean{Network.isClearing_iff_isLeast} shows that this agrees with Definition~\ref{def:clears}. Banks with $w_i=0$ are allowed. The structure \lean{OpenNetwork} encodes the solvent networks of Section~\ref{sec:openmodel}, and balanced networks embed into it with the same cost (\lean{OpenNetwork.toOpen_bailoutCost}). Tables~\ref{tab:lean} and~\ref{tab:leanopen} list the correspondence. The audit verifies all 935 declarations (761 theorems) across 12 Lean files, checking for unfinished proofs and dependencies beyond \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\begin{table}[p]
\caption{Balanced and netted networks in the \texttt{RogersVeraart} namespace.}\label{tab:lean}
\centering\footnotesize
\begin{tabularx}{\textwidth}{@{}L{5.6cm}Y@{}}
\toprule
Statement & Lean declaration\\
\midrule
Lemma~\ref{lem:primal} & \lean{Network.sStar_nonneg}, \lean{Network.short_sStar_bounds}, \lean{Network.sStar_eq}\\
Lemma~\ref{lem:clears} & \lean{Network.sStar_clearing}\\
Lemma~\ref{lem:converse} & \lean{Network.exists_order_of_clearing}\\
Theorem~\ref{thm:orders} & \lean{clearing_order_equivalence}, \lean{Network.isLeast_orderCost}, \lean{Network.bailoutCost_eq_iInf}\\
Equation \eqref{eq:HK} & \lean{Network.H_transpose_eq} (closed form, with $K$ given by a resolvent formula)\\
Proposition~\ref{prop:dual} & \lean{Network.dualY_nonneg}, \lean{Network.dualY_eq}, \lean{Network.At_dualY}, \lean{record_formula} (as a limit over finite horizons)\\
Theorem~\ref{thm:pairs}, $a\le b$, pathwise & \lean{score_add_score_rev_le} (finite paths)\\
Theorem~\ref{thm:pairs}, both cases & \lean{Network.record_sum_le_of_le}, \lean{Network.record_sum_le_of_ge} (for the vector $f$, linked to scores by \lean{Network.tendsto_pathE_score})\\
Theorem~\ref{thm:main}(i), inequality \eqref{eq:main} & \lean{reverse_pair_inequality}\\
Guarantee in Remark~\ref{rem:algo} & \lean{Network.min_reverse_pair_le}, \lean{Network.sStar_clearing}, \lean{bailout_guarantee} (not the operation count)\\
Theorem~\ref{thm:main}(ii) & \lean{sharp_constant}, with \lean{isLeast_K2} and \lean{K2_boundary_zero} for the pair\\
Lemma~\ref{lem:bone} & \lean{Network.boundary_fixed}, \lean{Network.boundary_spread}\\
Proposition~\ref{prop:bone} & \lean{boundary_positive_recovery}, \lean{boundary_zero_recovery}\\
Triangle ratio, Section~\ref{sec:triangle} & \lean{netted_lower_bound}, \lean{isLeast_C3}\\
$\cnet(0,1)=\frac13$ & \lean{netted_corner}\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[p]
\medskip
\caption{Solvent networks in Lean. The final block lists results supported by the written arguments and Python checks.}\label{tab:leanopen}
\centering\footnotesize
\begin{tabularx}{\textwidth}{@{}L{5.6cm}Y@{}}
\toprule
Statement & Lean declaration\\
\midrule
Lemma~\ref{lem:reduce} & \lean{OpenNetwork.reduce_clearing}, \lean{OpenNetwork.reduce_isReduced}, \lean{OpenNetwork.reduce_S}, \lean{OpenNetwork.IsReduced.excessive}\\
Lemma~\ref{lem:openorder}, order programs & \lean{OpenNetwork.sStar_nonneg}, \lean{OpenNetwork.sStar_clearing}, \lean{OpenNetwork.isLeast_orderCost}, \lean{OpenNetwork.bailoutCost_eq_iInf}\\
Lemma~\ref{lem:openorder}, cost formula & \lean{OpenNetwork.orderCost_eq}, \lean{OpenNetwork.tendsto_orderCost} (scores given by their one-step recursion)\\
Theorem~\ref{thm:openpairs} & \lean{OpenNetwork.pair_le_of_ge}, \lean{OpenNetwork.pair_le_of_le}, \lean{OpenNetwork.phaseOne_iff}\\
Theorem~\ref{thm:two} & \lean{OpenNetwork.bailoutCost_two}, \lean{OpenNetwork.two_identity}, \lean{OpenNetwork.isLUB_two_bank}\\
Proposition~\ref{prop:openedge} & \lean{OpenNetwork.isLUB_boundary}, \lean{OpenNetwork.isGreatest_phaseOne}\\
Theorem~\ref{thm:open}(ii) & \lean{OpenNetwork.isGreatest_phaseOne}, \lean{OpenNetwork.balanced_survives_iff}\\
\midrule
\multicolumn{2}{@{}l}{\texttt{RogersVeraart/FullSquare.lean}}\\
Rate \eqref{eq:rate} and order probabilities & \lean{OpenNetwork.clippedRate}, \lean{OpenNetwork.plackettLuceWeight}\\
Theorem~\ref{thm:clock} & \lean{OpenNetwork.perBank_expectation_le}\\
Corollary~\ref{cor:square}, Theorem~\ref{thm:open}(i) & \lean{OpenNetwork.bailoutCost_le_twoBankConst}, \lean{OpenNetwork.isLUB_solvent_all}\\
\midrule
Formula for $D$, Proposition~\ref{prop:tour} & Written proof and Python checks\\
Proposition~\ref{prop:small}, Theorem~\ref{thm:net}(ii) & Written proof and Python checks\\
Improvement $\Delta$, Section~\ref{sec:strict} & Written proof and Python checks\\
Example~\ref{ex:clip} & Exact order solves in Python\\
Examples~\ref{ex:loop} and~\ref{ex:path} & Exact arithmetic in Python\\
\bottomrule
\end{tabularx}
\end{table}

The formal proofs use a maximum principle for the payment systems. They compute record expectations by a finite recursion and pass to the limit in the horizon. For $a\le b$, an induction along the path gives the bound in \eqref{eq:parts}. For $a>b$, monotonicity in the record threshold gives the second bound in \eqref{eq:edge}.

\subsection{Numerical and algebraic checks}
Two independently written sets of scripts test the balanced results. For solvent networks, \texttt{verify\_unbalanced.py} solves the default equations jointly with each successive solvency test, using rational arithmetic. It enumerates every default set to check clearing both before and after reduction. It compares a rational ratio $h\ge0$ with the Phase II radical by checking that $g=(1-b)^2(1+b)-h(\lambda+\nu)$ is nonnegative and $g^2\ge4h^2\lambda\nu$. Tables~\ref{tab:num} and~\ref{tab:numopen} summarize the checks.

\begin{table}[p]
\caption{Reproducible verification summary. The excess is $Z=(B_\pi+B_{\pi^{\rev}})/(2\,c(a,b)\,W)-1$, and $Z>0$ would violate \eqref{eq:main}. The observed positive values are at the level of rounding error.}\label{tab:num}
\centering\small
\begin{tabularx}{\textwidth}{@{}YL{4.6cm}L{3.75cm}@{}}
\toprule
Check & Size & Outcome\\
\midrule
\multicolumn{3}{@{}l}{\emph{First set of scripts}}\\
Random balanced networks, inequality \eqref{eq:main} & 40,000 networks, up to 10 banks & largest $Z=4.1\cdot10^{-13}$\\
Differential evolution maximizing $Z$ & 43,800 evaluations in 24 runs, 5 and 6 banks & largest $Z=-4.6\cdot10^{-6}$\\
Exact rational primal and dual certificates & 5,040 in 2,520 reverse pairs: all 840 orders of two networks (5 and 6 banks), at 6 parameter pairs & all identities hold\\
\addlinespace
\multicolumn{3}{@{}l}{\emph{Independent scripts}}\\
Exact order programs rebuilt from $\Phi_s$, with \eqref{eq:cost} and \eqref{eq:main} & 3,000 reverse pairs, up to 5 banks & no violation\\
Exact enumeration of all fixed points at $s^*$ & 6,000 orders & only $w$, every time\\
Exact test of Lemma~\ref{lem:converse} on random injections & 4,738 clearing, 2,402 not & no counterexample\\
Exact injections with total $0.999\,B(L)$ & 6,808 & none clears\\
Structured networks, \eqref{eq:main}, \eqref{eq:edge}, \eqref{eq:agg} & 20,000 networks, up to 40 banks & largest $Z=6.7\cdot10^{-16}$\\
Path by path: \eqref{eq:pairs} for $a\le b$, \eqref{eq:edge} for $a>b$ & 20,000 paths & no violation\\
Fixed points at $b=1$ & 400 networks & no violation\\
Netting: \eqref{eq:small} and \eqref{eq:exc} with the exact law of the random order & 60 networks, 420 comparisons & no violation\\
Netting: uniform average against $c-\Delta$ & 160 networks, 9 parameter pairs each & largest excess $1.1\cdot10^{-16}$\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[p]
\caption{Verification summary for solvent networks (Section~\ref{sec:open}).}\label{tab:numopen}
\centering\small
\begin{tabularx}{\textwidth}{@{}YL{4.6cm}L{3.75cm}@{}}
\toprule
Check & Size & Outcome\\
\midrule
Expansion by \eqref{eq:bern} & 144 integer coefficients & all nonnegative\\
Rational clearing and \eqref{eq:perbank} & 460 orders, 180 bank means, 30 zero claims & all pass\\
Random solvent networks, best order after the reduction & 5,586 networks, up to 6 banks & none above $c^*$\\
Searches maximizing $B/S$, final values in rational arithmetic & 605 runs, up to 6 banks, 20 parameter pairs & none above $c^*$\\
One order and its reverse, \eqref{eq:openpairs} and \eqref{eq:opencost} & 6,000 orders, up to 12 banks & no violation\\
Enumeration of all fixed points at $s^*$, before and after the reduction & 800 networks, 2,160 cheaper injections & $s^*$ clears, none of the others\\
Unclipped rates, expected total & 256 searches, 3 to 6 banks & largest excess $1.7\cdot10^{-16}$\\
\bottomrule
\end{tabularx}
\end{table}

The local searches test small networks. Their results do not establish an inequality for the unclipped total. As a check on sensitivity, the verifier detects the excess in Example~\ref{ex:clip} and a violation on an alternating word when record factors are omitted. A separate diagnostic omits the maximum with $\rho$ in \eqref{eq:tail}. For a repeat with $w=z=1$ at $(2/5,3/4)$, this would require $\kappa(1+t)-\rho\ge0$ for the sum $t$ of distinct nonendpoint rates. The difference is $88/975$ at $t=2m$ but $-1/150$ at $t=m$, which a repeat cannot reach.

\clearpage
\subsection{Reproduction}
Run \texttt{bash verify\_all.sh} from the archived project directory to build and audit the formalization and run the short checks. The option \texttt{-{}-full} includes the searches. The script \texttt{paper\_checks.py} recomputes Tables~\ref{tab:c}, \ref{tab:net}, \ref{tab:bern} and~\ref{tab:open}, checks Figure~\ref{fig:phase} and Example~\ref{ex:clip}, and compares the cited names with the Lean sources.

\section{Scope and research disclosure}

\subsection*{Scope}
Theorem~\ref{thm:open} covers the full recovery square for every finite solvent network with zero diagonal and equal seniority of internal and external creditors. It gives a worst-case commitment. A particular network may need much less. The per-bank guarantee concerns the stated random order after reduction, for $a\le b<1$. The netting results concern balanced networks without reciprocal debts. Longer cycles may remain. The model excludes fundamental insolvency and changes to contracts during a rescue.

\subsection*{Use of AI tools}
The author used OpenAI Codex and Anthropic Claude extensively in the mathematical derivations, drafting, Lean formalization, verification scripts and independent checks of proposed arguments. Review of the clock proof led to an explicit stopping rule for the backward walk and the positive-claim example in Section~\ref{sec:clock}. The full integer calculation for the fixed-product inequality is given in \eqref{eq:bern} and Table~\ref{tab:bern}. Tables~\ref{tab:lean} and~\ref{tab:leanopen} identify the corresponding formal statements. The author takes responsibility for the paper.

\end{document}